\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx}
\usepackage{microtype,needspace,etoolbox,fancyhdr,caption}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\BeforeBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{5\baselineskip}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\arx}[1]{\doi{10.48550/arXiv.#1}}
\newcommand{\Star}{\ast}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\caseof}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\tikzset{vertex/.style={circle,fill=black,inner sep=1.65pt},
         every label/.style={font=\small},line cap=round,line join=round}
\hypersetup{pdftitle={Perfect one-factorizations of K66, K70 and K78 from pairs of even starters},
 pdfauthor={Mengyuan Niu and Guangfu Wang},pdfsubject={Factorizations of complete graphs},
 pdfkeywords={Perfect one-factorization, Hamilton cycle, even starter, terrace, automorphism group}}
\title{Perfect one-factorizations of $K_{66}$, $K_{70}$ and $K_{78}$ from pairs of even starters}
\author{Mengyuan Niu \and Guangfu Wang}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\boldmath Perfect one-factorizations of $K_{66}$, $K_{70}$ and $K_{78}$\\[3pt]
from pairs of even starters\par}
\vspace{3.5mm}
{\large Mengyuan Niu$^{\mathrm a}$\qquad Guangfu Wang$^{\mathrm b,*}$\par}
\vspace{1.8mm}
{\small\itshape
$^{\mathrm a}$School of Mathematics and Statistics, Zhengzhou University,\\
Zhengzhou 450001, China\\[1.3pt]
$^{\mathrm b}$School of Mathematics and Information Sciences, Yantai University,\\
Yantai, Shandong Province 264005, China\par}
\vspace{1.5mm}
{\small
$^{\mathrm a}$\href{mailto:mengyuanniu@gs.zzu.edu.cn}{\texttt{mengyuanniu@gs.zzu.edu.cn}}\qquad
$^{\mathrm b}$\href{mailto:gfwang@ytu.edu.cn}{\texttt{gfwang@ytu.edu.cn}}\\[1pt]
$^{*}$Corresponding author\par}
\end{center}
\begin{abstract}
Two one-factors are compatible if their union is a Hamilton cycle.
A one-factorization is perfect if its factors are pairwise compatible.
We construct two nonisomorphic perfect one-factorizations of each
of $K_{66}$ and $K_{70}$ and one of $K_{78}$. In each case the full
automorphism group is $C_{2n}\times C_2$, where the order of the
graph is $4n+2$. For $n\ge2$, we show that every perfect one-factorization of
$K_{4n+2}$ admitting an abelian group of order $4n$ with more than
one involution arises from two even starters and a common sign
function. We give a test using $3n-2$ symmetric binary matrices of
order $n$ and determine the rank of the linear part of the map
giving the mixed comparisons. Under the same group hypothesis,
fewer than $3n$ incompatible pairs imply that there are either
none or exactly $2n$. With exactly $2n$ such pairs the given group is the full
automorphism group. For primes $n\ge5$ the gap holds without the
commutativity assumption. We determine all possible numbers of
compatible pairs at orders $46$ and $54$ under this symmetry
condition. The least odd prime $p$ for which no perfect
one-factorization of $K_{4p+2}$ admits $C_{2p}\times C_2$ is $13$.
At order $54$ the restricted maximum is $1352$ out of $1378$.
An exhaustive computation gives exactly $69$ isomorphism classes
attaining it, of which $41$ require a repeated projected difference.
\end{abstract}

\section{Introduction}
A \emph{one-factor} of a graph is a perfect matching. A partition of
the edge set into one-factors is called a \emph{one-factorization}.
Two distinct one-factors are \emph{compatible} if their union is a
Hamilton cycle. A one-factorization is called \emph{perfect} if any
two of its one-factors are compatible.

In 1963 Kotzig \cite[p.~80]{Kotzig} conjectured that $K_v$ has a
perfect one-factorization for every even $v\ge4$. The two classical
constructions give such factorizations for $v=q+1$ and $v=2q$,
where $q$ is an odd prime. We refer to Rosa \cite{Rosa} for a survey.
Cheng and Sgueglia \cite{CS} proved that, as $v$ tends to infinity
through even integers, $K_v$ has a one-factorization containing
$(1-o(1))v$ pairwise compatible factors.

When both $v-1$ and $v/2$ are composite, several of the small
orders have been settled by constructions with starters.
Wolfe \cite{Wolfe} and Pike \cite{Pike} used even starters
to obtain perfect one-factorizations of $K_{52}$ and $K_{56}$,
respectively. More recently,
Maciosowski \cite{Mac} constructed two perfect one-factorizations
of $K_{92}$ using starters in $\mathbb Z_{91}$. The orders $66$,
$70$ and $78$ occur in the list of open cases in \cite[Section~1]{Mac}
and in a subsequent preprint on $K_{64}$ \cite{Yuu}.
We give explicit constructions for these three orders.

Two one-factorizations are \emph{isomorphic} if a bijection of the
vertex sets takes the factors of one onto the factors of the other.
We say that a one-factorization \emph{admits} a group if its
automorphism group contains a subgroup isomorphic to that group.
Let $C_j$ denote the cyclic group of order $j$ and put
$H_n=C_{2n}\times C_2$.

\begin{theorem}\label{main}
For $n=16,17,19$, the graph $K_{4n+2}$ has a perfect one-factorization
with full automorphism group $H_n$. For each of $n=16$ and $n=17$
there are at least two nonisomorphic such factorizations.
\end{theorem}

We obtain all five factorizations by the same construction.
We start with two even starters in $\Z_{2n}$. Each gives a family
of $2n$ one-factors on $4n+2$ vertices. One further one-factor
completes the partition. Within either family the Hamilton cycles
are obtained by lifting Hamilton paths on $2n+1$ points. The
way in which the two families fit together is determined by
$\lfloor n/2\rfloor$ signs, and only $n$ pairs consisting of one
factor from each family need to be considered. Section~\ref{lift} gives the construction. Section~\ref{cert}
contains the five pairs of starters and a direct verification of
Theorem~\ref{main}. None of the searches in the later sections is
needed to verify these examples.

Ihrig
\cite[Theorem~3.13(c)]{Ihrig86} showed how a suitable involution
of a perfect one-factorization produces a smaller perfect
one-factorization. In our construction $H_n$ contains two such involutions. We use
their projections simultaneously and determine the common sign
function forced by the edge partition. Theorem~\ref{conversethm} shows that the construction
characterizes perfect one-factorizations admitting an abelian
group of order $4n$ with more than one involution. Sections~\ref{paths}
and~\ref{ranksec} give a matrix test for these factorizations and
determine which parameters the mixed comparisons recover.

How many pairs can fail to be compatible if we keep the symmetry?
By Theorem~\ref{nonab} and Corollary~\ref{equal}, for such an abelian group the number of
incompatible pairs is $0$, $2n$ or at least $3n$. When exactly $2n$ pairs are incompatible, the group is already
the full automorphism group. If $n$ is a prime
at least five, we can omit the assumption of commutativity.

Wagner \cite{Wagner} studied the maximum number of compatible
pairs in one-factorizations of complete graphs. At the other
extreme, a factorization without a compatible pair is called
antiperfect \cite{Allsop}. Van Cleemput and Zamfirescu \cite{VZ}
realized every count from $0$ to $10$ in one-factorizations of
$5$-regular graphs of prescribed genus. Here we fix both the
complete graph and a condition on its automorphism group.
At order $54$ the unrestricted maximum is $\binom{53}{2}=1378$
since $53$ is prime. The restriction changes the maximum.

\begin{theorem}\label{sharp}
For an odd prime $p$, let $\mathcal S_p$ be the set of numbers of
compatible unordered pairs of distinct factors in one-factorizations
of $K_{4p+2}$ admitting a subgroup of order $4p$ with more than one
involution. Then
\[
\begin{aligned}
 \mathcal S_{11}&=\{0\}\cup\{11k:2\le k\le88\}\cup\{990\},\\
 \mathcal S_{13}&=\{0\}\cup\{13k:2\le k\le104\},
\end{aligned}
\]
where $k$ is integral. At order $54$, exactly $69$ isomorphism
classes under this restriction attain the maximum $1352$ out of $1378$. Each has full
automorphism group $H_{13}$. The least odd prime $p$ for which no
perfect one-factorization of $K_{4p+2}$ admits $H_p$ is $13$.
\end{theorem}

We prove Theorem~\ref{sharp} in Sections~\ref{small} and~\ref{spectra}.
The distinction between a perfect factorization and a maximizer at
order $54$ is important here. A projection of the latter may have
repeated differences. In fact, restricting both projections to even
starters would give only $28$ of the $69$ classes. We conclude with
an application of Theorem~\ref{main} to graph codes in Section~\ref{code}.

\section{Lifting two even starters}\label{lift}
Let $G$ be an additive abelian group of order $2n$, $n\ge2$, with
a unique involution $\rho$, that is, a unique element of order two.
Set $\Omega=G\cup\{\Star\}$, with translations
fixing $\Star$, and put $R(x)=x+\rho$ on $G$, $R(\Star)=\Star$.
Elements of $G$ will be called finite indices.
A matching missing just one vertex will be called a
\emph{near-matching}. In particular, the near-matching $I$ given
below misses $\Star$.
\[
 I=\bigl\{\{x,R(x)\}:x\in G\bigr\} .
\]
The indices in a pair of $I$ are called \emph{opposite}.
An unordered pair in $\Omega$ is \emph{ordinary} if it
has distinct endpoints and is outside $I$. A \emph{seed} $P$ is a
perfect matching on $\Omega\setminus\{0\}$ whose $n-1$ finite edges
have differences representing the elements of $G\setminus\{0,\rho\}$ once up to sign.
Removing its edge at $\Star$ gives the usual even starter \cite{Anderson,BMW}.
The translates $P+t$ partition the ordinary pairs, since each nonopposite finite edge has a translation orbit of size $2n$ determined by its unsigned difference, and the $2n$ star edges form one orbit.

Adding a new vertex adjacent to the missed point of each matching
in $\{I\}\cup\{P+t:t\in G\}$ gives the standard one-factorization
of $K_{2n+2}$ from this even starter \cite[Theorem~3]{Anderson}. Here $I$ misses $\Star$
and $P+t$ misses $t$. Deleting that vertex turns each
Hamilton cycle of two factors into a Hamilton path, and conversely.

\subsection{Building the factors}
Given two seeds $P_0,P_1$, put $V=\Omega\times\F$, where $\F$ is the
field of two elements. Define $\phi_q(x,b)=(R^{qb}(x),b)$ for $q\in\F$.
Choose a symmetric function $\beta$ on the ordinary pairs with values
in $\F$ such that
\begin{equation}\label{sign}
 \beta(x+t,y+t)=\beta(x,y)=\beta(x,R(y)),
 \qquad \beta(x,\Star)=0 \quad(x\in G).
\end{equation}
The first equalities hold for every ordinary pair and every $t\in G$,
with $\Star+t=\Star$. For $q\in\F$
and $t\in G$, the factor $L_{q,t}$ consists of the edge
$\{\phi_q(t,0),\phi_q(t,1)\}$, called its bridge, and the edges
\begin{equation}\label{edges}
 \bigl\{\phi_q(x,b),\,\phi_q(y,b+q+\beta(x,y))\bigr\}
 \qquad(\{x,y\}\in P_q+t,\ b\in\F).
\end{equation}
The two choices of $b$ make this independent of the ordering of $x,y$.
Write $A_t=L_{0,t}$ and $B_t=L_{1,t}$. One more factor $D$ consists
of a copy of $I$ in each layer and the edge joining the two stars.

\begin{proposition}\label{criterion}
The factors $D,A_t,B_t$ $(t\in G)$ partition $E(K_{4n+2})$.
They form a perfect one-factorization if and only if both conditions hold.\nopagebreak
\begin{enumerate}
\item For each $q$, any two distinct members of
$\{I\}\cup\{P_q+t:t\in G\}$ form a Hamilton path on $\Omega$.
\item $A_0\cup B_d$ is a Hamilton cycle for one $d$ in each coset
of $\langle\rho\rangle$ in $G$.
\end{enumerate}
\end{proposition}
\begin{proof}
Before applying $\phi_q$, both copies of every matched index are
covered once, and the bridge covers both copies of the missed index.
Thus every factor is a matching of the required size. The $A_t$ bridges account for all finite pairs with equal
indices in different layers. The $B_t$ bridges account for all
opposite finite indices in different layers. The remaining
opposite pairs and the star pair belong to $D$. For an edge $\{(u,b),(v,c)\}$ with ordinary
index pair, its indices in the coordinates of $\phi_q$ are
$R^{qb}(u),R^{qc}(v)$. By \eqref{sign}, either choice of $q$ gives
the same value $\beta(u,v)$, since symmetry also allows $R$ to be applied to the first index. Consequently $q=b+c+\beta(u,v)$ is
forced, and exactly one translate of $P_q$ contains the resulting
index pair. This proves the partition.

In the coordinates of either $\phi_q$, $D$ is the lift of $I$ with
a copy of each pair in each layer and a bridge at $\Star$. For a pair in the same family (allowing $D$), delete both bridges. Then
each edge of the projected union lifts to two independent edges between two
fibres of size two. Here the fibre over $x$ consists of $(x,0)$
and $(x,1)$ in these coordinates. A Hamilton path thus lifts to two disjoint paths,
joined at their ends by the bridges. Conversely, identify the two vertices of each fibre in a connected union.
Discard the bridges and retain one projected edge for each pair of
lifts in a factor. The resulting connected multigraph has two vertices
of degree one and all other vertices of degree two. It is a Hamilton path.

Translation by $s$ sends $L_{q,t}$ to $L_{q,t+s}$. The layer swap
$\tau(x,b)=(x,b+1)$ fixes every $A_t$ and sends $B_t$ to $B_{t+\rho}$,
since $\phi_1^{-1}\tau\phi_1(x,b)=(R(x),b+1)$. Both operations
preserve $D$. Thus $(A_i,B_j)$ is equivalent to $(A_0,B_{j-i})$ and
to $(A_0,B_{j-i+\rho})$. This proves the mixed-pair reduction.
\end{proof}

For cyclic $G=\Z_{2n}$, with $\rho=n$, the sign on finite pairs is just a function
of their difference modulo $n$, taken up to sign. Translate the first endpoint to zero. Applying $R$ adds $n$ to the second endpoint, and symmetry negates the difference. Conversely, every such function on
nonzero differences modulo $n$ satisfies \eqref{sign} after assigning
zero to the star pairs. There are $\lfloor n/2\rfloor$ independent bits.

For comparison with Li and Shu \cite[Section~5]{LS}, label the
finite vertices by $2x+b$ in $\Z_{4n}$. Deleting $D$ leaves a
$2$-quasi-bipyramidal one-factorization in their terminology.
Indeed, the missing finite edges are the opposite pairs, translation
adds $2$, and the mate of the first star can be chosen as $0$ and
$1$ in the two respective base factors. Here the layer involutions
specify the two projections and compatibility with $D$ is required
as well.

\begin{proposition}\label{prime}
If $2n+1$ is prime, there exists a seed $P$ in $\Z_{2n}$ such that
the construction with $P_0=P_1=P$ and $\beta=0$ is perfect.
\end{proposition}
\begin{proof}
This is the classical construction on two layers \cite{Rosa}
in multiplicative coordinates. Put $q=2n+1$ and identify
$\Z_{2n}$ with $\mathbb F_q^\times$ via a primitive element.
Identify $\Star$ with the field zero. Translation becomes scaling
and $R$ becomes negation. The missed group index corresponds to the field element $1$. Use the pairs $\{x,2-x\}$ for $x\ne1$
as both seeds. For $q\ge11$ the nonzero pairs are obtained by
multiplying both entries of the starter $E_A$ in
\cite[Section~3]{BMW} by $2$. For each ratio $r\notin\{0,1,-1\}$ the unique
ordered finite edge with second entry $r$ times the first starts
at $2/(1+r)$. This proves the difference condition.

For $z\in\mathbb F_q$ the same-layer factors are the two copies
of $x\leftrightarrow 2z-x$ away from $z$, joined at $z$ by a bridge.
The case $z=0$ is $D$. The other factors are the cross matchings
$x\mapsto x-2z$ for $z\ne0$. Two distinct reflections have product
a nonzero translation, a $q$-cycle. Thus the two corresponding
near-matchings form a Hamilton path, since a component is invariant
under both reflections. Two cross matchings give a Hamilton cycle
by the same translation argument. Contracting a cross matching
$x\mapsto x+c$ against a same-layer factor at $z$ gives the two
near-matchings at $z$ and $z-c$, with their missed vertices joined.
The resulting graph is connected, so the original union of the two factors is a Hamilton cycle.
\end{proof}

\subsection{Detecting short cycles by orbits}
An alternating cycle of length four can often be detected without
forming the mixed union. We give the counting identity behind this
test.
For the rest of this section let $G=\Z_{2n}$ and let $H_n$
act by translations and the layer swap. For $E\subseteq F$ write
$V(E)$ for the set of endpoints of edges in $E$. Put
\[
 \mathcal U_k(F)=\{H_n\cdot V(E): E\subseteq F,\ |E|=k\},
\]
taking orbits in the set of all $2k$-subsets of $V$.

\begin{proposition}\label{orbit-test}
Suppose both projected families pass condition~1 of
Proposition~\ref{criterion}. Let $2c_{t,1},\ldots,2c_{t,h_t}$ be
the component lengths of $A_0\cup B_t$. For $1\le k\le 2n$,
\[
\begin{aligned}
 |\mathcal U_k(A_0)|=|\mathcal U_k(B_0)|
  &=\frac12\left(\binom{2n+1}{k}+\binom n{\lfloor k/2\rfloor}\right),\\
 |\mathcal U_k(A_0)\cap\mathcal U_k(B_0)|
  &=\sum_{t=0}^{n-1}[z^k]\prod_{i=1}^{h_t}(1+z^{c_{t,i}}).
\end{aligned}
\]
In particular the factorization is perfect if and only if the two
orbit sets are disjoint for every $2\le k\le n$.
\end{proposition}
\begin{proof}
A vertex set is \emph{closed} under a factor if it is a union of endpoint pairs of that factor.
No nonempty proper subset is closed under two different factors of
one family, as their union is connected. Thus any group element
carrying one such set closed under $A_0$ to another closed under
$A_0$ stabilizes $A_0$. The stabilizer of $A_0$ has order two and
acts on the edges by fixing the bridge and interchanging $n$ pairs.
A fixed choice of $k$ edges takes $\lfloor k/2\rfloor$ pairs and
includes the bridge precisely for odd $k$. Orbit counting proves
the first formula, also for $B_0$.

A set in a common orbit determines a unique factor from each family
under which it is closed. Conversely such a set is a union of components
of the corresponding mixed pair. Each orbit of mixed pairs has exactly
one representative $(A_0,B_t)$ with $0\le t<n$, and the stabilizer
of a mixed pair is trivial. Indeed the only nonidentity element
fixing $A_0$ is $\tau$, which takes $B_t$ to $B_{t+n}$. Hence each
common orbit contributes exactly one set at one representative.
Counting component subsets by size gives the second formula.
A disconnected union has a component of length at most $2n$,
and common edges are impossible. This proves the last assertion.
\end{proof}

At $n=19$ each of $A_0$ and $B_0$ gives $380$ orbits for $k=2$.
A common orbit detects a four-cycle in a mixed pair. For a fixed
sign set, index the second seeds by these orbits, storing a bit vector
of seeds for each orbit. For each first seed the union of its lists
can be excluded in a single pass. This leaves only the surviving
seed pairs for direct Hamiltonicity tests.

\subsection{A small example}
Take $n=3$, write $6$ for $\Star$, and take $\beta=0$ and
\[
 P_0=\{\{1,2\},\{3,5\},\{4,6\}\},\qquad
 P_1=\{\{1,5\},\{2,3\},\{4,6\}\}.
\]
Both seeds have unsigned finite differences $1,2$. The paths
$I\cup P_0$ and $I\cup P_1$ starting at $0$ are respectively
$(0,3,5,2,1,4,6)$ and $(0,3,2,5,1,4,6)$.
Comparing each seed with its own translates by $1,2,3$ gives
a Hamilton path in each case. Label $(x,b)$ by $2x+b$. With this
labeling \eqref{edges} gives
\[
\begin{aligned}
 A_0&=\{\{0,1\},\{2,4\},\{3,5\},\{6,10\},\{7,11\},\{8,12\},\{9,13\}\},\\
 B_0&=\{\{0,7\},\{2,5\},\{9,10\},\{4,1\},\{11,6\},\{8,13\},\{3,12\}\}.
\end{aligned}
\]
The mixed tests reduce to three cycles. Starting at $0$ with the
edge in $A_0$, their cyclic orders are
\[
\begin{array}{c@{\quad}l}
 A_0\cup B_0 &(0,1,4,2,5,3,12,8,13,9,10,6,11,7),\\
 A_0\cup B_1 &(0,1,8,12,5,3,6,10,13,9,2,4,7,11),\\
 A_0\cup B_2 &(0,1,2,4,11,7,12,8,5,3,10,6,9,13).
\end{array}
\]
This proves perfection by Proposition~\ref{criterion}.
Figure~\ref{fig:path} illustrates the comparison with $D$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.48cm,y=1cm, every node/.style={font=\small}]
 \foreach \i/\v in {0/0,1/3,2/5,3/2,4/1,5/4,6/\Star}{
  \node at (\i,0.97) {$\v$};
  \node[vertex] at (\i,0.61) {};
 }
 \foreach \i in {0,2,4} \draw[thick] (\i,0.61)--++(1,0);
 \foreach \i in {1,3,5} \draw[thick,dashed] (\i,0.61)--++(1,0);
 \foreach \i/\a/\b in {0/0/1,1/6/7,2/10/11,3/4/5,4/2/3,5/8/9,6/12/13}{
   \node[vertex,label=above:{$\a$}] at (\i,-0.41) {};
   \node[vertex,label=below:{$\b$}] at (\i,-1.05) {};
 }
 \foreach \y in {-0.41,-1.05}{
   \foreach \i in {0,2,4} \draw[thick] (\i,\y)--++(1,0);
   \foreach \i in {1,3,5} \draw[thick,dashed] (\i,\y)--++(1,0);
 }
 \draw[thick,dashed] (0,-0.41)--(0,-1.05);
 \draw[thick] (6,-0.41)--(6,-1.05);
\end{tikzpicture}
\caption{The path $I\cup P_0$ and its lift $D\cup A_0$ at order $14$.
Solid edges belong to $I$ and $D$, respectively. The two vertical
edges join the ends of the lifted paths.}\label{fig:path}
\end{figure}

\section{Five explicit factorizations}\label{cert}
Take $G=\Z_{2n}$ and label $(x,b)$ by $2x+b$, writing $2n$ for $\Star$.
For finite indices define $\delta_n(x,y)$ as the smaller of the two
nonnegative residues of $\pm(x-y)$ modulo $n$. On finite ordinary pairs let
$\beta(x,y)=\one_{\{\delta_n(x,y)\in S\}}$, and set the sign of
each star pair to zero. Table~\ref{tab:seeds} gives
the signs and the seeds. We write $(x,y)$ for the unordered pair
$\{x,y\}$. In each row for $P_q$, the entries cover
$1,\ldots,2n-1,\Star$ once and the unsigned differences of the
finite pairs in $\Z_{2n}$ are precisely $1,\ldots,n-1$.
Thus Proposition~\ref{criterion} gives five one-factorizations.

\begin{table}[htbp]
\centering\small
\caption{Pairs of seeds for Theorem~\ref{main}.}\label{tab:seeds}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}ll@{}}
\toprule
\multicolumn{2}{@{}l}{$66$ I$\qquad S=\{1,2,3,4,6\}$}\\[1pt]
$P_0$&$(1,2), (3,9), (4,\Star), (5,27), (6,15), (7,19), (8,21), (10,12),$\\
&$(11,25), (13,16), (14,29), (17,22), (18,26), (20,31), (23,30), (24,28)$\\
$P_1$&$(1,12), (2,30), (3,29), (4,26), (5,14), (6,19), (7,10), (8,23),$\\
&$(9,21), (11,18), (13,31), (15,17), (16,24), (20,25), (22,\Star), (27,28)$\\
\midrule
\multicolumn{2}{@{}l}{$66$ II$\qquad S=\{2,4,7,8\}$}\\[1pt]
$P_0$&$(1,2), (3,22), (4,\Star), (5,30), (6,28), (7,16), (8,26), (9,24),$\\
&$(10,14), (11,17), (12,23), (13,25), (15,20), (18,21), (19,27), (29,31)$\\
$P_1$&$(1,4), (2,9), (3,23), (5,27), (6,7), (8,19), (10,25), (11,20),$\\
&$(12,31), (13,17), (14,16), (15,29), (18,24), (21,26), (22,30), (28,\Star)$\\
\midrule
\multicolumn{2}{@{}l}{$70$ I$\qquad S=\{1,2,4,8\}$}\\[1pt]
$P_0$&$(1,4), (2,29), (3,21), (5,31), (6,19), (7,27), (8,18), (9,11), (10,22),$\\
&$(12,16), (13,32), (14,15), (17,28), (20,26), (23,\Star), (24,33), (25,30)$\\
$P_1$&$(1,28), (2,27), (3,15), (4,19), (5,16), (6,20), (7,25), (8,14), (9,11),$\\
&$(10,18), (12,33), (13,\Star), (17,22), (21,31), (23,24), (26,30), (29,32)$\\
\midrule
\multicolumn{2}{@{}l}{$70$ II$\qquad S=\{1,3,4,6,7,8\}$}\\[1pt]
$P_0$&$(1,4), (2,32), (3,8), (5,\Star), (6,33), (7,19), (9,20), (10,25), (11,27),$\\
&$(12,26), (13,15), (14,24), (16,29), (17,18), (21,30), (22,28), (23,31)$\\
$P_1$&$(1,8), (2,32), (3,5), (4,27), (6,22), (7,17), (9,31), (10,13), (11,30),$\\
&$(12,33), (14,28), (15,24), (16,21), (18,26), (19,20), (23,29), (25,\Star)$\\
\midrule
\multicolumn{2}{@{}l}{$78\qquad S=\{1,2,3,4\}$}\\[1pt]
$P_0$&$(1,19), (2,23), (3,35), (4,13), (5,6), (7,31), (8,36), (9,32), (10,21),$\\
&$(11,33), (12,17), (14,16), (15,28), (18,26), (20,24), (22,29), (25,37), (27,30),$\\
&$(34,\Star)$\\
$P_1$&$(1,2), (3,21), (4,27), (5,33), (6,35), (7,34), (8,13), (9,17), (10,24),$\\
&$(11,23), (12,25), (14,31), (15,37), (16,18), (19,22), (20,26), (28,32), (29,36),$\\
&$(30,\Star)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The Hamilton cycles}
Let $m_F$ be the permutation sending a vertex to its mate in $F$.
On a component of $F\cup J$ of length $2k$, the product $m_Jm_F$
has two cycles of length $k$. Thus the union is Hamiltonian exactly
when the first return time of vertex $0$ is $2n+1$.

Put $L=2n+1$ and $\pi=m_Jm_F$. The required period is $L$
if and only if
\begin{equation}\label{period}
 \pi^L(0)=0,\qquad \pi^{L/r}(0)\ne0\quad\text{for each prime }r\mid L.
\end{equation}
Indeed, every proper divisor of $L$ divides $L/r$ for some such $r$.

By translation, interchanging the factors and applying the layer
swap, it suffices to test
\[
\begin{array}{ll}
 (A_0,A_i),\ (B_0,B_i)&1\le i\le n,\\
 (A_0,D),\ (B_0,D),&\\
 (A_0,B_d)&0\le d<n .
\end{array}
\]
The first two lines account for $2\binom{2n}{2}+4n$ pairs and the
last for $4n^2$. Thus we have $3n+2$ tests, giving $50$, $53$ and
$59$ tests per example at the three orders. For each pair put $x_0=0$
and successively take $x_{j+1}=m_J(m_F(x_j))$. The values of $j<L$
needed in \eqref{period} are $3,11$ for $L=33$, $5,7$ for $L=35$,
and $3,13$ for $L=39$. For example, in Case~I at order $66$ the
walk alternating $A_0$ and $B_0$ starts
\[
 0,1,48,57,2,5,22,\ldots .
\]
Here $(x_3,x_{11},x_{33})=(22,25,0)$. In all $265$ comparisons the
two shorter powers give nonzero entries and $x_L=0$. Thus the five constructions can be checked using only
Table~\ref{tab:seeds} and the recurrence above.

\subsection{Distinguishing the factorizations}
Color every edge by its factor, writing $c(x,y)$ for its color. Put
\[
 h(F,J)=\big|\{c(m_F(x),m_J(x)):x\in V\}\big|.
\]
This counts the colors of the distance-two chords of the alternating
cycle. The minimum $h_*$ over factor pairs and its multiplicity $b_*$
are invariant under every isomorphism, since it permutes vertices
and colors together. For other invariants see \cite[Section~4]{GW}.

We include the following direct check of all pairs. For each row
of Table~\ref{tab:seeds}, form $D$ and the $4n$ matchings by
\eqref{edges}. For each edge $xy$ in a factor $F$, put
$m_F(x)=y$, $m_F(y)=x$ and $c(x,y)=c(y,x)=F$.
For every unordered pair of distinct factors $F,J$ compute the
first return above and count the distinct entries of the list
\[
 \big(c(m_F(x),m_J(x))\big)_{x=0}^{4n+1}.
\]
\begin{table}[ht]
\centering
\caption{Direct checks of the five constructions. The return time is
the same for every pair in a row.}\label{tab:cert}
\begin{tabular}{lrrrrrr}
\toprule
Case & Factors & Edges & Pairs & Return time & $h_*$ & $b_*$\\
\midrule
$66$ I &65&2145&2080&33&23&64\\
$66$ II&65&2145&2080&33&23&32\\
$70$ I&69&2415&2346&35&25&34\\
$70$ II&69&2415&2346&35&27&17\\
$78$&77&3003&2926&39&25&38\\
\bottomrule
\end{tabular}
\end{table}
Table~\ref{tab:cert} gives the results. At order $66$ it is the
multiplicity that separates the examples. At order $70$ the minima
themselves differ. The calculation tests $11\,778$ unordered pairs in
total, without assuming any symmetry.

\subsection{Automorphisms}
\begin{lemma}\label{fullgroup}
Suppose $2n+1$ and $4n+1$ are composite. Every perfect
one-factorization obtained in Section~\ref{lift} has full
automorphism group $G\times\langle\tau\rangle$.
\end{lemma}
\begin{proof}
The involution $R$ acting on both layers fixes precisely the two
stars. It is a modified $P$-element in the terminology of
\cite[Definition~3.12(a)]{Ihrig86}. By Ihrig's theorem \cite[Theorem~5.5]{Ihrig86}, an involution
with a fixed vertex can be noncentral only at orders $q+1$ or
$2q$ for a prime $q$. Thus $R$ is central. By
\cite[Theorem~5.9(a)]{Ihrig86} the order of the full group divides
$4n$. The translations and the layer swap already give $4n$
automorphisms.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Table~\ref{tab:cert} gives perfection and nonisomorphism. The pairs
$(2n+1,4n+1)$ are $(33,65)$, $(35,69)$ and $(39,77)$.
Lemma~\ref{fullgroup} therefore applies to all five examples.
\end{proof}

In particular the vertex orbits have sizes $4n$ and $2$, and
the factor orbits have sizes $1,2n,2n$. None of the examples is
isomorphic to a standard development from a single starter or a
single even starter \cite{BMW,Ihrig86}. The former would supply a
subgroup of order $4n+1$. The latter would supply a subgroup of
order $4n$ fixing two vertices individually, whereas the full group
has no fixed vertex.

\begin{lemma}\label{isom}
Consider two lifts over $\Z_{2n}$, using primes for the second
set of data. They are isomorphic if there are a unit $a\in\Z_{2n}$
and a bit $e$ such that
\[
 P'_{q+e}=aP_q\quad(q=0,1),\qquad
 \beta'(ax,ay)=\beta(x,y)+e
\]
on finite ordinary pairs, where multiplication by $a$ fixes $\Star$.
If both lifts are perfect and $2n+1,4n+1$ are composite, the
condition is also necessary.
\end{lemma}
\begin{proof}
First suppose the extra hypotheses hold and the lifts are isomorphic.
Both full groups equal $H_n$ by Lemma~\ref{fullgroup}. Any isomorphism
$\pi$ thus normalizes $H_n$ and preserves the two-star orbit. The
pointwise stabilizer of this orbit is the translation subgroup $G$.
Conjugation sends translation by $1$ to translation by a unit $a$,
and $\tau$ to $R^e\tau$ for some bit $e$, since these are the only
involutions outside $G$. Here $R$ acts on both layers. By composing
with an element of the target group we may assume $\pi(0,0)=(0,0)$.
The regular action on the finite vertices then forces
\[
 \pi(x,b)=(ax+neb,b),\qquad
 \pi\phi_q(x,b)=\phi_{q+e}(ax,b)\quad (x\in G).
\]
The bridge at $0$ in family $q$ maps to the bridge at $0$ in
family $q+e$, so projection of the whole factor gives
$P'_{q+e}=aP_q$. Comparing layer differences in \eqref{edges} gives
the stated equation for finite pairs, using all translates. Since
the star signs are zero on both sides, $\pi$ must interchange the
stars exactly when $e=1$. For sufficiency, without the extra hypotheses, the displayed permutation
with this star action sends $D$ to $D$ and $L_{q,t}$ to
$L'_{q+e,at}$, as follows directly from \eqref{edges}.
\end{proof}

For a second way to distinguish the examples, let $u_q$ be the
mate of $\Star$ in $P_q$. The multiset of additive orders of $u_0,u_1$
is invariant by Lemma~\ref{isom}. At order $66$ the two pairs of
star mates are $(4,22)$ and $(4,28)$. Thus the multiset is $\{8,16\}$ in
Case I and $\{8,8\}$ in Case II. At order $70$, multiplication by a
unit permutes the eight unsigned length classes, and a family exchange
complements the signs. Hence $\{|S|,8-|S|\}$ is invariant. Its two
values are $\{4,4\}$ and $\{6,2\}$.

\section{Symmetry and the two projections}\label{converse}
\subsection{A converse for abelian groups}
In Ihrig's terminology \cite[Definition~3.12]{Ihrig86}, a fixed-point-free
involution fixing more than one factor is \emph{reductive}.
The quotient associated with one such involution is described in
\cite[Theorem~3.13(c)]{Ihrig86}. We recover the two quotient
factorizations together, including the rule that couples their lifts.
For general results on automorphism groups see \cite{Ihrig}.
The use of a single quotient in an enumeration is also discussed
by Ivanov and Tertitski \cite[Section~3]{IT}.

\begin{theorem}\label{conversethm}
Let $n\ge2$. If a perfect one-factorization of $K_{4n+2}$ admits
an abelian automorphism subgroup $H$ of order $4n$ with more than
one involution, it is isomorphic to a factorization of
Section~\ref{lift}. Under this labeling $H=G\times\langle\tau\rangle$,
where $G$ has order $2n$ and a unique involution. Conversely every
perfect factorization in Section~\ref{lift} admits such a subgroup.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{conversethm}]
A nonidentity automorphism fixes at most two vertices. Indeed,
three fixed vertices determine two incident edges of distinct colors.
Their Hamilton cycle is preserved, and fixing two adjacent vertices
of a cycle fixes the entire cycle. We will also use the fact that there is at most one involution
fixing a specified pair of vertices $u,v$. Indeed, it can fix only
the factor containing $uv$, since a fixed factor must pair $u$
with another fixed vertex. Every transposition in its cycle
decomposition defines a setwise fixed edge and hence lies in
this factor. The fixed pair and the factor thus determine the
involution.

\caseof{The action.}
As $H$ is abelian, a point stabilizer fixes its entire orbit. Every
orbit of size at least three is therefore regular. If all orbits had
size at most two, every element would square to the identity. Moreover
the kernel on any orbit of size two would have order $2n\ge4$. Two
different involutions in this kernel would fix the same pair, which
is impossible by the preceding observation. If every orbit were a singleton, the action would be trivial. Hence there is one regular orbit of size $4n$.

The two remaining vertices are interchanged by some element of $H$,
again by uniqueness of an involution fixing a given pair. The kernel
$G$ on this pair has order $2n$ and hence contains an involution.
By uniqueness this is its only involution, denoted by $\rho$.
Choose an involution $\tau$ outside $G$. Then $H=G\times\langle\tau\rangle$.
Use the regular action to label the large orbit by $G\times\F$,
and label the remaining pair by $(\Star,0),(\Star,1)$. The involution
$\rho$ acts as $R$ on both layers, so its unique fixed factor is $D$.

\caseof{The two families.}
Put $\sigma_q=\rho^q\tau$ for $q=0,1$, writing products here as
permutation composition. Both involutions preserve $D$. Each $\sigma_q$ swaps the stars. Its $2n$ other
transpositions are outside $D$, since they exchange the layers. The factor
of each transposition edge is fixed by $\sigma_q$. Conversely, for
any fixed factor $F\ne D$, the involution acts on $D\cup F$ by a
reflection through the star edge, as it exchanges the endpoints of
that edge. A reflection through an edge fixes just that edge and the edge opposite to it. The latter has color $F$, since the opposite edge is $2n+1$ steps away and the colors alternate.
Hence $F$ contains exactly one transposition edge. The two sets of
$2n$ factors are disjoint, as a common fixed factor would be fixed
by $\rho$. They exhaust all factors outside $D$.

In $\phi_q$ coordinates the involution $\sigma_q$ simply exchanges
the layers. Label the fixed factors other than $D$ by the indices $t$
of their unique bridges. Every nonbridge edge in such a factor belongs to an
orbit of two edges under $\sigma_q$. These edges cover both fibres over the projected endpoints. Projection of the nonbridge
edges, one edge per orbit, therefore gives a matching missing
$t$. Since $H$ is abelian, translation by $t$ sends the factor at $0$ to the factor at $t$. The projected
union of any two factors in this family, also allowing $D$, is a
Hamilton path by the connectedness argument in Proposition~\ref{criterion}.
This argument also excludes repeated projected edges, which would
give isolated two-edge components in the projected multigraph.
Thus the $2n$ projected matchings partition the $2n^2$ ordinary
pairs. If two finite pairs in the projected factor at $0$
had the same difference up to sign, a nonzero translation would
map one to the other, contrary to the partition. The $n-1$
finite differences therefore give precisely the seed condition.

\caseof{The signs.}
For each ordinary pair let $s_q(x,y)$ be the layer difference of its
lift in $\phi_q$ coordinates. These bits are translation invariant.
In the physical layer $0$, the edge with indices $x,y$ occurs in
exactly one family, so $s_1(x,y)=1+s_0(x,y)$. For the physical edge
from $(x,0)$ to $(y,1)$, the two possible index pairs are
$\{x,y\}$ and $\{x,R(y)\}$. Exactly one of $s_0(x,y),s_1(x,R(y))$
is one. Hence $s_0(x,y)=s_0(x,R(y))$. If necessary, interchanging
only the two stars commutes with the group action and changes the common value of $s_0(x,\Star)$ to
zero. Taking $\beta=s_0$ proves \eqref{sign} and \eqref{edges}.
The converse follows from the translations and layer swap of
Proposition~\ref{criterion}.
\end{proof}

Any subgroup $G$ of $H_n$ of order $2n$ with a unique involution is cyclic.
Indeed its odd part lies in the cyclic odd part of $H_n$, and
its Sylow $2$-subgroup is cyclic by the unique involution property
and the structure theorem for finite abelian groups.

\subsection{A gap in the number of incompatible pairs}
Let $b(\mathcal F)$ count the incompatible unordered pairs of
distinct factors of $\mathcal F$. The following result also applies
to nonabelian groups when $n$ is a prime at least five.

\begin{theorem}\label{nonab}
Let $n\ge2$. Suppose a one-factorization $\mathcal F$ of $K_{4n+2}$
admits a group $H$ of order $4n$ with more than one involution.
Assume that $H$ is abelian or that $n$ is a prime at least five.
If $b(\mathcal F)<3n$, then $b(\mathcal F)\in\{0,2n\}$ and the
following hold.
\begin{enumerate}
\item $H=G\times\langle\tau\rangle$ is abelian. It has one orbit
of size two, the stars, and is regular on the remaining vertices.
The kernel $G$ on the stars has a unique involution $R$.
\item The factor $D$ containing the star edge is compatible with
every other factor. The factors off $D$ form two regular $G$-orbits,
fixed pointwise by $\tau$ and $R\tau$, respectively.
\item If $b(\mathcal F)=2n$, the incompatible pairs are precisely
$\{F_x,F_{x+t}\}$ for $x\in G$ in one of the two orbits, indexed by
translation, where $t\in G$ has order greater than two.
\end{enumerate}
For prime $n\ge5$ we have $H\cong H_n$.
\end{theorem}
\begin{proof}
A nonidentity automorphism with $f\ge2$ fixed vertices fixes exactly
$f-1$ factors, by considering the mate of one fixed vertex. Each
fixed factor restricts to a perfect matching on the fixed set, so
$f$ is even and these factors are pairwise incompatible. Thus
\begin{equation}\label{fixedbound}
 \binom{f-1}{2}\le b(\mathcal F)<3n .
\end{equation}

\caseof{An observation.}
Suppose an involution $R$ fixes exactly two vertices, called stars,
and belongs to a group $G$ of order $2n$ fixing them individually
and acting freely on the factors other than the factor $D$ of their
edge. Every transposition of $R$ belongs to $D$. For $F\ne D$,
\begin{equation}\label{anti}
 D\cup F\text{ is connected}\quad\Longleftrightarrow\quad
 F\cup R(F)\text{ is connected}.
\end{equation}
Indeed, $R$ preserves each edge of $D$ setwise, hence the vertex set
of each component of $D\cup F$. This proves the reverse implication.
If $D\cup F$ is a Hamilton cycle, delete the star edge. The resulting
path runs between the stars through $2n$ successive pairs interchanged
by $R$. Between consecutive pairs $F$ and $R(F)$ give a matching of
size two. At each end the corresponding star joins the two vertices
of the terminal pair. This proves the forward implication. A failure
involving $D$ gives $2n$ such failures by the action of $G$, and
at least $n$ more by \eqref{anti}. Thus $D$ is universally compatible.

\caseof{Reduction to an abelian group for $n=p$ prime, $p\ge5$.}
The number of Sylow $p$-subgroups of $H$ divides $4$ and is $1$
modulo $p$. Since $p\ge5$, there is a unique such subgroup $P$.
The number of its fixed vertices is $2$ modulo $p$. It is therefore
at least two. Applying \eqref{fixedbound} to a generator of $P$
shows that it is even and equal to two, since the next possibility
is $2p+2$. Call these vertices the stars and
let $D$ contain their edge. Normality of $P$ makes their pair
$H$-invariant, and $D$ is the only factor fixed by $P$.

Every involution $h$ in $H$ fixes at most two vertices. To see
this, suppose it fixes $f\ge4$. If $h$ centralizes $P$, its fixed
set is a union of $P$-orbits. Since $h$ preserves the star pair, it fixes zero or two
stars. Hence it fixes a positive even multiple of $p$ vertices outside
the stars. But $\binom{2p-1}{2}>3p$, contradicting \eqref{fixedbound}.
Otherwise $h$ acts on $P$ by inversion. Its $p$ conjugates under
$P$ are distinct, and the product of any two distinct conjugates
generates $P$. Hence their sets of fixed factors intersect pairwise
only in $D$. The $\binom{f-1}{2}$ incompatible pairs from each
conjugate are disjoint as sets of pairs. This gives at least $3p$
incompatible pairs, again a contradiction.

An involution fixing the two stars has just one fixed factor, namely
$D$. All its transpositions are edges of $D$, so there is at most
one such involution. As $H$ has more than one, the kernel $G$ on
the stars has order $2p$. Its unique involution $R$ is central in
$H$ by normality of $G$. Thus $G=P\times\langle R\rangle$ is cyclic.
It acts freely on the finite vertices, since every
nontrivial subgroup contains $P$ or $\langle R\rangle$ and neither fixes a finite
vertex. It acts freely on the factors other than $D$ by considering
the mate of one star. These factors therefore form two $G$-orbits of length $2p$.
By \eqref{anti}, $D$ is compatible with every other factor.

An involution $h$ outside $G$ swaps the stars. If it fixed
two vertices, $D$ would be its only fixed factor, so $h$ and $R$
would agree away from the stars and the two fixed vertices. This
is impossible since $hR$ is also an involution and would fix at
least $4p-2$ vertices. Thus every outside involution is fixed-point-free,
and none transposes a finite edge of $D$, by applying the same
conclusion to $hR$. As $D$ is universally compatible, the reflection
argument of Theorem~\ref{conversethm} applies. Each of its transpositions other than the star edge lies in a
fixed factor, and each fixed factor off $D$ contains exactly one
such transposition. Thus each outside involution fixes exactly $2p$ factors other than $D$. No two distinct outside involutions fix the same factor
other than $D$, since their product belongs to $G\setminus\{1\}$. There are at most two
outside involutions. Conjugation by $h$ on the cyclic group $G$ is
either trivial or inversion, since the only square roots of $1$
modulo $2p$ are $\pm1$. Inversion would make every element of $Gh$
an involution. Thus $H=G\times\langle h\rangle\cong H_p$.

\caseof{The abelian case for arbitrary $n$.}
For a compatible pair $F,J$, the common stabilizer $H_F\cap H_J$
acts faithfully on the Hamilton cycle preserving its two colors.
The subgroup of rotations has order dividing both $2n+1$ and
$4n$, hence is trivial. The common stabilizer has order at most
two and any nonidentity element is a reflection without fixed
vertices. In particular, if the two factor orbits have sizes
$j,l$, then
\[
 2\ge |H_F\cap H_J|\ge\frac{4n}{jl},\qquad jl\ge2n .
\]
Since $H$ is abelian, stabilizers coincide within an orbit. Thus
every orbit of size less than $2n$ consists of pairwise incompatible
factors.

Let $S$ be the union of these smaller orbits. The only other orbit
sizes are $2n$ and $4n$, so $|S|\in\{1,2n+1,4n+1\}$. Suppose
$|S|>1$. A singleton orbit is incompatible with all other members
of $S$ by the product bound. Two singletons give at least $4n-1$
incompatible pairs. A unique singleton gives at least $2n$ pairs
and the remaining orbits in $S$ contribute at least $n$ more
internally. Thus there are no singletons.

In the graph of incompatible pairs on $S$ the degree sum is less
than $6n$. Choose a vertex of minimum degree. Its degree is at
most two, so its orbit size $j$ is two or three. At most one of
its incompatible partners is outside its orbit. Hence in every
other orbit in $S$ it has a compatible partner, and each such
orbit has size at least $2n/j$.

If $|S|=4n+1$, the minimum degree is at most one and $j=2$.
For $n\ge3$ the degree sum is at least $2+(4n-1)(n-1)>6n$.
For $n=2$ the remaining orbits would all have size two, contrary
to oddness. If $|S|=2n+1$ and $j=2$, the remaining $2n-1$ factors
must form one orbit, but $2n-1\nmid4n$. Finally $j=3$ requires
$3\mid n$. For $n\ge6$ all remaining sizes are at least $2n/3\ge4$,
giving degree sum at least $6+3(2n-2)=6n$. For $n=3$ the remaining
four factors form one orbit or two orbits of size two. In the latter
case $2\cdot2<2n$ forces all cross pairs to be incompatible. Either
way the two sets of three and four factors contribute at least
$3+6=9$ incompatible pairs. This proves $|S|=1$.

Write $D$ for the unique fixed factor. At most one involution
fixes just $D$. Indeed such an involution has at most two fixed
vertices and interchanges the ends of every edge of $D$ with at
most one exception. The product of two distinct such involutions
would fix at least $4n-2$ vertices, contrary to \eqref{fixedbound}.
Thus the other $4n$ factors cannot form one regular orbit, since
$H$ has more than one involution. They form two orbits of size $2n$.

Each orbit contains a compatible pair since $\binom{2n}{2}\ge3n$.
Its stabilizing involution fixes every factor of that orbit.
On the cycle of any compatible pair in the orbit it acts by a
fixed-point-free reflection. The two fixed edges are opposite and
have different colors. By transitivity each factor in the orbit
therefore contains exactly one transposition of the involution.
The two stabilizing involutions $h,k$ are distinct, since otherwise
one involution would have at least $4n$ transpositions. Every
transposition of $h$ lies in a fixed factor, so exactly one of its
$2n+1$ transpositions lies in $D$. Since $k$ commutes with $h$
and preserves $D$, it preserves this edge and swaps its ends.
Call the ends stars. The involution $R=hk$ fixes only $D$ as
a factor, so its only fixed vertices are the stars.

The star pair is $H$-invariant since $R$ is central. Any involution other than $h,k$ fixes just $D$, so $R$ is the only
one. The kernel $G$ on the stars has order $2n$ with unique involution
$R$, and
$H=G\times\langle h\rangle$. Since $h,k$ swap the stars, $G$
acts freely on factors off $D$ and hence freely on finite vertices
by considering the edge from a star. An outside element fixing a
finite vertex would have square in $G$ fixing that vertex and
would therefore be an involution. But the only involutions
outside $G$ are $h,k$, both fixed-point-free. This proves regularity.
Put $\tau=h$. The observation \eqref{anti} now gives the
compatibility of $D$ with every other factor.

Every pair off $D$ other than $\{F,R(F)\}$ has trivial stabilizer
in $G$, since a nonidentity stabilizer would swap the two factors
and have order two. A mixed pair has trivial stabilizer even in
$H$, since the two factor orbits have distinct stabilizers of
order two. Hence any nonempty set of incompatible pairs consists
of just one $G$-orbit of size $2n$ within one family, as claimed.
\end{proof}

\subsection{The equality case}
Let $\mathcal B$ be the graph on the factors of $\mathcal F$ in which
two factors are adjacent when they are incompatible. Following
Duncan and Ihrig \cite[Definition~1.2]{DI}, we call $\mathcal F$
\emph{almost perfect} if any three distinct factors have connected
union.

\begin{corollary}\label{equal}
Under the hypotheses of Theorem~\ref{nonab}, let $b(\mathcal F)=2n$.
Then the full automorphism group of $\mathcal F$ is $H$.
The graph $\mathcal B$ consists of $2n+1$ isolated vertices and
$2n/d$ disjoint cycles of length $d$, where $d>2$ is the order
of the step $t$ in Theorem~\ref{nonab}. If $d\ne3$, the
factorization is almost perfect. In particular, for prime $n\ge5$
it is almost perfect and $d=n$ or $2n$.
\end{corollary}
\begin{proof}
The description of $\mathcal B$ follows by taking the cosets of
$\langle t\rangle$. If $d\ne3$, every three factors contain a
compatible pair. Write $\mathcal A$ for the set of nonisolated
vertices of $\mathcal B$. Let $K$ be the kernel of the action of the
full group on $\mathcal A$. It contains the involution $\sigma$
outside $G$ fixing this family pointwise.

Choose two compatible factors in $\mathcal A$, which is possible
since $2n\ge4$ and each has just two incompatible partners.
On their Hamilton cycle $K$ preserves both colors, so its action
on vertices is free. Its rotations form a cyclic subgroup $T$
of order $s$ dividing $2n+1$, as a color-preserving rotation has
even step. All other elements are reflections. Hence $T$ consists
of the odd-order elements of $K$. It is characteristic in $K$
and thus normal in the full group.

If $s>1$, no nonidentity element of $G$ can centralize $T$.
Otherwise $T$ would preserve the fixed set of that element, namely
the star pair, contrary to its odd order and free action. Thus
$G$ embeds in $\operatorname{Aut}(T)$, giving
\[
 2n\le\varphi(s)\le s-1\le2n ,
\]
where $\varphi$ denotes Euler's function. Hence $s=2n+1$ is prime.
A generator of $T$ has two cycles of length $s$. Each factor of
$\mathcal A$ has an edge between these cycles since $s$ is odd.
Its translates exhaust that factor. In cyclic coordinates each
factor therefore has the form $i\mapsto i+c$ from the first cycle
to the second. Two distinct such matchings form a Hamilton cycle
since $s$ is prime, contrary to the definition of $\mathcal A$.
Thus $T=1$ and $K=\langle\sigma\rangle$.

Consequently $\sigma$ is central in the full group. The only
isolated vertex of $\mathcal B$ fixed by $\sigma$ is $D$, so
the full group preserves $D$. A nonidentity automorphism cannot
fix more than two vertices, since it would then fix $D$ and
another factor and the fixed set would be closed under both.
Every conjugate of $R$ fixes the ends of one edge of $D$ and
interchanges the ends of all the other edges. Two distinct such
involutions would have a nonidentity product fixing $4n-2$ vertices.
Thus $R$ is central and the star pair is invariant. If an
automorphism $g$ fixes a finite vertex, it fixes its mate in $D$.
Its square fixes these two vertices and the stars, so $g^2=1$.
A nonidentity $g$ would give another involution of the same form
as $R$ with a different fixed pair, which is impossible. The full
group acts freely on the $4n$ finite vertices and contains $H$ of
order $4n$. This proves equality.
\end{proof}

The condition on $d$ cannot simply be dropped. Take $n=9$,
$G=\Z_{18}$ and $S=\{3\}$. Use the following seeds.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$P_0$&$(1,8),(2,4),(3,16),(5,13),(6,12),(7,11),(9,10),(14,17),(15,\Star)$\\
$P_1$&$(1,6),(2,12),(3,10),(4,8),(5,11),(7,9),(13,\Star),(14,17),(15,16)$
\end{tabular}
\end{center}
The test of Section~\ref{cert} gives precisely the $18$ incompatible
pairs $\{A_i,A_{i+6}\}$, each with cycle lengths $4,4,6,12,12$. The three factors $A_0,A_6,A_{12}$
all preserve $\{0,6,12\}\times\F$, since $A_0$ has a bridge
at $0$ and $P_0$ contains $(6,12)$. Their union is disconnected.

\section{A criterion using binary matrices}\label{paths}
\subsection{Even starters and terraces}
Throughout this section $G=\Z_{2n}$, $n\ge2$, and $m=\lfloor n/2\rfloor$.
A \emph{basic terrace} is a permutation $X=(x_0,\dots,x_{n-1})$
of $\Z_n$ starting at $0$ such that the $n-1$ steps have each
unsigned length $1\le d<n/2$ twice and, for even $n$, length $n/2$
once, where a step $x\to y$ has length $\delta_n(x,y)$. We always represent a residue modulo $n$ by
an integer in $[0,n-1]$. Write $[x,e]=x+ne$ in $\Z_{2n}$ for $e\in\F$.

We use Anderson's correspondence between even starters and symmetric
sequencings \cite[Theorem~2]{Anderson}, together with the lift of a
terrace to a symmetric sequencing \cite{Anderson87,Ollis}.
Replacing $\{\Star,u\}$ by $\{0,u\}$ closes the path $I\cup P$
on the finite points in Anderson's formulation. We record the
correspondence in coordinates because the layer choices will enter
our matrices. For the lift count see the observation following
\cite[Theorem~6]{Ollis}.

\begin{lemma}\label{encoding}
Seeds $P$ for which $I\cup P$ is a Hamilton path are in bijection
with pairs $(X,\lambda)$ of a basic terrace and a vector
$\lambda\in\F^m$.
\end{lemma}
\begin{proof}
Start at $0$ and trace $I\cup P$ to $\Star$. Contracting the $I$-edges
and omitting $\Star$ orders the residues in a path $X$. Write $a(x)$
for the bit of the point at which we leave the pair over $x$.
Since we first traverse $\{0,n\}$, we have $a(0)=1$. The
edges of $P$ are
\[
 \{[x,a(x)],[y,1+a(y)]\}\quad (x\to y \text{ in } X),
 \qquad \{[x_{n-1},a(x_{n-1})],\Star\}.
\]
A step of length $d$ lifts to an edge of unsigned length $d$ or $n-d$ in $\Z_{2n}$.
Since the finite edges of $P$ have lengths $1,\dots,n-1$ exactly once,
$X$ is a basic terrace.

For the first step of length $d$ set $z=\lambda_d$, and for the
second, if present, set $z=1+\lambda_d$. Define the outgoing bits by
\begin{equation}\label{bits}
 a(y)=a(x)+1+z+\one_{\{2|x-y|>n\}}\quad(x\to y).
\end{equation}
For $2d<n$ this chooses length $d$ if $z=0$ and $n-d$ if $z=1$.
Indeed, when the endpoint bits agree the length is $|x-y|$, and
otherwise it is $n-|x-y|$. When $2d=n$ the length is independent
of the bits, so $\lambda_d$ records the free choice of endpoint.
This recovers every assignment uniquely and the displayed edges
reconstruct the required path and seed.
\end{proof}

Translation by $t$, $0\le t<n$, replaces $X$ by $X+t$ and its bits by
\begin{equation}\label{carry}
 a_t(x+t)=a(x)+\lfloor(x+t)/n\rfloor\pmod 2,
\end{equation}
with the argument reduced modulo $n$. For a linear order $L$ on
the residues let $C_L$ be the binary matrix with
$(C_L)_{xy}=1$ if and only if $y$ is no later than $x$ in $L$.
It acts by prefix sums, and $C_L\tr$ by suffix sums. All rows and
columns are indexed by residues, independently of the order used.
For a vector $v$, let $\diag(v)$ denote the diagonal matrix with
diagonal $v$.

\subsection{The matrices}
Take two basic terraces $X,Y$ with vectors $\lambda,\mu$ and outgoing
bits $a,b$, respectively. Let $s\in\F^m$ give the signs
$\beta(x,y)=s_{\delta_n(x,y)}$ for finite ordinary pairs. All matrices
below are over $\F$. Denote the identity matrix by $I_n$.

For the comparisons within the first family take $1\le t<n$, let
$Z=X+t$, $c=a_t$, $C=C_X$ and $T=C_Z$, and put
\begin{equation}\label{N}
 N_t(X,a)=C+T+\diag(a+c).
\end{equation}
Use the analogous $N_t(Y,b)$ for the second family.
For the mixed comparisons take $0\le t<n$. Now let $Z=Y+t$, $c=b_t$,
$C=C_X$, $T=C_Z$, $f=a+c$. Write
$W(x,y)=f(x)+f(y)+s_{\delta_n(x,y)}$ for $x\ne y$.
For $L=X,Z$ define the diagonal matrix $D_L$ by
\[
 (D_L)_{xx}=
 \begin{cases}
 W(x,y)&\text{if $y$ immediately follows $x$ in $L$},\\
 f(x)&\text{if $x$ is last in $L$}.
 \end{cases}
\]
Define
\begin{equation}\label{M}
 M_t=C\tr T+T\tr C+C+T+C\tr(I_n+D_X)C+T\tr D_Z T .
\end{equation}

\begin{theorem}\label{matrix}
For the data $(X,Y,\lambda,\mu,s)$, let $P_0,P_1$ be the
two seeds. Write $\kappa(J)$ for the number of components of a graph $J$.
Then
\[
\begin{aligned}
 \kappa(P_0\cup(P_0+t))&=1+\dim\ker N_t(X,a) &&(1\le t<n),\\
 \kappa(P_1\cup(P_1+t))&=1+\dim\ker N_t(Y,b) &&(1\le t<n),\\
 \kappa(A_0\cup B_t)&=1+\dim\ker M_t &&(0\le t<n).
\end{aligned}
\]
The lift is perfect if and only if all $3n-2$ matrices in
\eqref{N} and \eqref{M} are nonsingular. Each is symmetric of order $n$ and affine in the $3m$
bits of $(\lambda,\mu,s)$. Every perfect one-factorization of $K_{4n+2}$ admitting
$H_n$ is obtained this way up to relabeling.
\end{theorem}
\begin{proof}
The sum $C+T$ is symmetric since it records disagreements of two
orders. Symmetry and affine dependence now follow from the formulas.
For a graph with $k$ components, the binary vertex labelings constant
on components form a space of dimension $k$. Quotienting by the
constant labelings gives dimension $k-1$. We compute this quotient
for each test.

\caseof{One family.} Put $P=P_0$.
The comparisons with $I$ hold by Lemma~\ref{encoding}. For the other
comparisons translate one seed to $0$ and exchange the seeds if
necessary, leaving shifts $1,\dots,n$. The shift $n$ always works.
Indeed, along each successive pair of residues in $X$, $P$ and $P+n$
together give a matching between the two fibres. This gives two paths from $0$ and $n$
whose far ends are joined at $\Star$.

The within-family formula is a specialization of the extended
Cohn--Lempel equality \cite{CL,Traldi}. To see the correspondence,
add a point adjacent to the two missed indices, suppress this point
and $\Star$, and identify $[x,0]$ with $[x,1]$ for each residue $x$,
retaining all edge occurrences. The resulting $4$-regular multigraph
has an Euler circuit with word $X$ followed by the reverse of $Z$.
Two residues interlace exactly when their relative orders differ.
At $x$ the incoming half-edges of the two visits have bits $1+a(x)$
and $c(x)$, and the outgoing ones have bits $a(x)$ and $1+c(x)$.
The transition that restores the original vertices always changes
visits. It pairs the two incoming half-edges precisely when
$a(x)\ne c(x)$. Hence the matrix of \cite[Theorem~4]{Traldi}
is exactly \eqref{N}. We give the short calculation with vertex
labels as it will also be used for the mixed comparisons.

For a shift $1\le t<n$, add a new point joined to the two missed
indices of $P$ and $P+t$. Those two indices are already in the
same component, since they are the only vertices of odd degree.
The number of components is unchanged. Set the new label to zero. Let $v_x$ be the
sum of the labels on $[x,0],[x,1]$. The outgoing labels along $X$
are $u=Cv$ since the first incoming label is zero and each next
incoming label equals the preceding outgoing label. Along $Z$ they
are $w=Tv$. Both last labels equal $\sum_x v_x$, the common label
at $\Star$. The two descriptions of each fibre agree exactly when
\[
 u_x+w_x=(a(x)+c(x))v_x .
\]
Conversely, given a solution $v$, set
\[
 \mathcal L([x,e])=u_x+(e+a(x))v_x=w_x+(e+c(x))v_x,
 \qquad \mathcal L(\Star)=\sum_x v_x .
\]
This gives label zero at both missed indices. The prefix sum
relations imply equality across every edge, so it recovers the
unique normalized labeling corresponding to $v$.
Thus the augmented projected union has $1+\dim\ker N_t(X,a)$
components. The same reasoning applies to $Y$.

\caseof{Two families.}
Write a finite physical vertex as $([x,e],\ell)$. Over each $x$ use
the two independent coordinates
\[
 h=e+a(x),\qquad k=e+\ell+c(x).
\]
For $A_0$ and $B_t$ the edges of \eqref{edges} between finite fibres
become, respectively,
\begin{align*}
 (x,0,k)&\sim(y,1,k+1+W(x,y)) &&(x\to y\text{ in }X),\\
 (x,h,0)&\sim(y,h+W(x,y),1)   &&(x\to y\text{ in }Z).
\end{align*}
Indeed an $A$-edge changes $\ell$ by $s_{\delta_n(x,y)}$ and a
$B$-edge changes it by $1+s_{\delta_n(x,y)}$, with the latter using
$e+\ell$ as the projected bit. The bridges join both vertices with
$h=1$ over the first residue of $X$, and both with $k=1$ over the
first residue of $Z$. Let $x_*,z_*$ be the last residues of $X,Z$.
Suppressing the two star vertices preserves components and gives
\[
 (x_*,0,k)\sim (z_*,k+1+f(x_*)+f(z_*),0).
\]
Indeed the star layer at the first end is $k+f(x_*)$, and at the
second it is the $h$-coordinate plus $1+f(z_*)$.

Every binary function of two bits has a unique multilinear expression. Write the labeling on each fibre as
\[
 F_x(h,k)=g_x+u_x k+w_x h+v_x hk.
\]
For a step of $X$, adding the two equalities of labels across its
edges gives $u_x=u_y+v_y$. The first bridge gives $u_{x_0}=v_{x_0}$.
On $Z$ one obtains $w_x=w_y+v_y$ on a step $x\to y$ and
$w_{z_0}=v_{z_0}$ at its initial vertex $z_0$. Consequently
\[
 u=Cv,\qquad w=Tv,\qquad u_{x_*}=w_{z_*}=\sigma=\sum_x v_x.
\]
Thus the coefficients of $k$ in the two labels on the ends of
a suppressed star path agree. The remaining equalities, obtained by taking $k=0$ or $h=0$, are
\begin{align*}
 g_x+g_y&=w_y+(1+W(x,y))u_x &&(x\to y\text{ in }X),\\
 g_x+g_y&=u_y+W(x,y)w_x &&(x\to y\text{ in }Z),\\
 g_{x_*}+g_{z_*}&=(1+f(x_*)+f(z_*))\sigma .
\end{align*}

Normalize by adding a global constant to set $g_{x_*}=(1+f(x_*))\sigma$.
Then $g_{z_*}=f(z_*)\sigma$. This also covers $x_*=z_*$, when the last
equation forces $\sigma=0$. Put $\xi=g+w$ and $\eta=g+u$.
Summing the recurrences backwards from the terminals gives
\[
 \xi=C\tr\big(w+(I_n+D_X)u\big),\qquad
 \eta=T\tr\big(u+D_Zw\big).
\]
Indeed, $\xi_x+\xi_y=w_x+(1+W(x,y))u_x$ on an $X$-step,
and $\xi_{x_*}=w_{x_*}+(1+f(x_*))u_{x_*}$. On a $Z$-step,
$\eta_x+\eta_y=u_x+W(x,y)w_x$ with $\eta_{z_*}=u_{z_*}+f(z_*)w_{z_*}$. The two formulas define the same
$g$ precisely when $\xi+\eta=u+w$, which is $M_t v=0$.
Conversely, given $v\in\ker M_t$, recover $u,w$ by the prefix
sums and set $g=\xi+w=\eta+u$. Taking successive differences of
the suffix sums recovers the two step equations, and their terminal
values give the star equation. Hence we have a bijection with the
normalized labelings, and $A_0\cup B_t$ has $1+\dim\ker M_t$ components. Proposition~\ref{criterion} now proves the equivalence.
The last assertion follows from Theorem~\ref{conversethm} and
Lemma~\ref{encoding}.
\end{proof}

\subsection{The parameters at orders 66, 70 and 78}
We write a vector $v\in\F^m$ as the integer
$\sum_{d=1}^m v_d2^{d-1}$, called its mask. Table~\ref{tab:paths}
gives the ordered terraces and masks corresponding to
Table~\ref{tab:seeds}. The first and second lines of each entry give
$X$ and $Y$, respectively.

\begin{table}[htb]
\centering\small
\caption{Terraces and masks for the five factorizations.}\label{tab:paths}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llr@{}}
\toprule
Case & $X,Y$ & $(\lambda,\mu,s)$\\
\midrule
$66$ I & $(0,13,14,7,3,9,11,5,8,12,10,2,1,6,15,4)$ & $(11,105,47)$\\
& $(0,8,7,10,4,9,5,14,2,11,12,1,15,13,3,6)$ &\\
\addlinespace[3pt]
$66$ II & $(0,7,12,6,3,11,1,2,5,14,10,8,9,13,15,4)$ & $(118,24,202)$\\
& $(0,14,6,7,3,8,2,9,10,5,11,4,1,13,15,12)$ &\\
\addlinespace[3pt]
$70$ I & $(0,11,9,3,4,1,8,13,15,14,5,10,7,16,12,2,6)$ & $(97,234,139)$\\
& $(0,5,16,12,15,3,6,7,8,14,4,2,10,1,11,9,13)$ &\\
\addlinespace[3pt]
$70$ II & $(0,1,4,13,15,2,7,14,6,16,12,9,3,8,10,11,5)$ & $(240,192,237)$\\
& $(0,7,15,2,3,5,6,12,16,4,10,13,11,14,9,1,8)$ &\\
\addlinespace[3pt]
$78$ & $(0,1,5,6,18,7,12,17,8,11,14,16,3,10,2,4,13,9,15)$ & $(337,145,15)$\\
& $(0,3,2,1,7,15,18,16,6,12,14,5,10,17,9,13,8,4,11)$ &\\
\bottomrule
\end{tabular}
\end{table}
For instance, the last record gives $\lambda=337$, $\mu=145$
and $s=15$ in mask notation. Formula~\eqref{bits} recovers both
starters of order $78$, and $15=1+2+4+8$ gives the four signs.
At order $78$ all $55$ matrices have rank $19$. For the displayed
pair of paths at this order, only the recorded triple works.
Indeed testing $0,\ldots,511$ in \eqref{N} leaves only the indicated
mask for each path. Testing the $512$ sign masks in \eqref{M} then
leaves just the recorded sign mask. More precisely, for the fixed
paths and path masks $337,145$, let $h(s)$ count the nonsingular
mixed matrices for the sign mask $s$. Direct elimination gives
\begin{multline*}
 \sum_{s=0}^{511} z^{h(s)}
 =4+14z+33z^2+86z^3+119z^4+88z^5\\
 {}+68z^6+59z^7+25z^8+10z^9+4z^{10}+z^{11}+z^{19}.
\end{multline*}
Only $s=15$, corresponding to $S=\{1,2,3,4\}$, contributes $z^{19}$.

In both cases at order $70$ all $49$ matrices have rank $17$.
For either fixed ordered pair of paths at this order, the displayed
triple of masks is the unique successful one. To check this, for each
path retain the masks among $0,\ldots,255$ for which all $16$ matrices
of \eqref{N} have full rank. This gives the singleton lists
$(97),(234)$ and $(240),(192)$, respectively. For each surviving pair
testing the $256$ sign masks by \eqref{M} gives just $139$ and $237$,
respectively. At order $66$ all $46$ matrices have rank $16$ in each
case, and for these fixed paths the other successful triples are
$(94,60,47)$ in Case I and $(35,77,202)$ in Case II. These computations use Gaussian elimination over $\F$.
The next theorem explains the duplication at even $n$.

For the search at order $78$, a terrace can be split at its middle
residue into two nine-step paths. The two paths must meet only there,
and their length counts must sum to two for each unsigned length.
After the within-family tests, one can vary the relative unit
multiplier and the signs, using Proposition~\ref{orbit-test} to
discard pairs that give a four-cycle. The uniqueness statements
above concern only the displayed ordered pairs of terraces.

\section{Rank of the parameter map}\label{ranksec}
\subsection{The cyclic case}
For fixed terraces, two choices of the parameters may give the same
tuple of mixed matrices. We determine when this happens. As in
Section~\ref{paths}, put $m=\lfloor n/2\rfloor$.

\begin{theorem}\label{rank}
For any two basic terraces on $\Z_n$, $n\ge4$, the linear part of
\[
 (\lambda,\mu,s)\longmapsto (M_t)_{0\le t<n}
\]
has rank $3m$ for odd $n$ and $3m-1$
for even $n$. In the latter case the nonzero kernel element toggles
both path masks in exactly the odd lengths and leaves the signs
unchanged. It also preserves simultaneous nonsingularity in \eqref{N}.
\end{theorem}
\begin{proof}
Compare two assignments giving the same mixed matrices. Write $A,B,S$
for the changes in $a,b,s$. Then $A(0)=B(0)=0$, and the change in
$f$ at shift $t$ is $F_t(x)=A(x)+B(x-t)$, since the carry in
\eqref{carry} cancels. For an order $L$ let $U_L(x)$ be the sum of
$S_{\delta_n(i,j)}$ over the steps $i\to j$ from $x$ to the end of $L$.

The change in the $(x,y)$ entry of $C\tr D_X C$ is the sum of the
diagonal changes of $D_X$ from the later of $x,y$ in $X$ to the end.
Writing $z$ for that later residue, telescoping gives $F_t(z)+U_X(z)$.
The term $T\tr D_Z T$ gives the analogous expression in $Z$.
On the diagonal the two $F_t(x)$ terms cancel. Hence
$U_X(x)=U_Y(x-t)$ for all $x,t$. Both functions are constant and
vanish at the last residue, so successive differences give $S=0$.

Write $\partial_d A(x)=A(x)+A(x+d)$ and likewise for $B$.
For $d\ne0$ compare $x,x+d$ in $X$ and $y,y+d$ in $Y$.
If the orders are opposite, take $t=x-y$. The off-diagonal entry
at $(x,x+d)$ now gives
\begin{equation}\label{opposite}
 \partial_d A(x)=\partial_d B(y).
\end{equation}
For each $d\ne0$ both comparisons occur in each order, since the
permutation $x\mapsto x+d$ has nontrivial cycles. Thus
$\partial_d A$ is constant separately on the ascents and descents
of this comparison.

Let $L$ consist of all $d$ for which $\partial_d A$ is constant on
the whole group. It is a subgroup by
$\partial_{d+e} A(x)=\partial_d A(x)+\partial_e A(x+d)$.
If $d\notin L$ the two comparison values are distinct. For $h\in L$,
$\partial_d A(x+h)=\partial_d A(x)$, so translation by $h$ preserves
the relative order of any two residues in different cosets of $L$.
Each coset is therefore an interval in $X$. Indeed, for any two
cosets the number of elements of the second preceding an element of
the first is independent of the latter element by translation.
No element of the second can separate two of the first.
Counting steps within cosets now gives
\[
 n-n/|L|=|L|-1.
\]
The right side counts the nonzero elements of $L$ by the terrace property, with
a self-inverse step length counted once. Thus $|L|=1$ or $n$.

If $|L|=1$, every comparison of distinct residues $x,y$ changes
under translation by $t$ exactly when
\[
 A(x)+A(x+t)+A(y)+A(y+t)=1.
\]
For a triple, summing this expression over the three pairs gives
zero. The order of every triple therefore changes by an even
permutation, so every translation preserves the cyclic order obtained
by closing $X$. In particular translation by $1$ acts by some fixed
rotation of this order, since it preserves the successor relation.
It is an $n$-cycle, so the rotation step $j$ is coprime to $n$.
Taking the $j^{-1}$ power modulo $n$ shows that successive entries of
$X$ differ by a fixed residue. This contradicts the terrace property for $n\ge4$, since there are at least two unsigned lengths.

Consequently $L=\Z_n$ and $A$ is additive since $A(0)=0$.
For each $y$ and $d\ne0$ one can choose an opposite comparison
in $X$, so \eqref{opposite} gives $\partial_d B(y)=A(d)$.
Taking $y=0$ gives $B=A$. For odd $n$ this forces
$A=0$, and then both masks are unchanged by \eqref{bits}.
For even $n$ the only other possibility is $A(x)=x\bmod 2$.
By \eqref{bits} this toggles precisely the odd coordinates of
both masks. Conversely this change gives a constant $F_t$ for
each $t$, so the two suffix contributions cancel in every entry.
This proves the rank assertion by rank-nullity.

The individual matrices in \eqref{N} change by
$(t\bmod 2)I_n$. Multiplication by the unit $1+n$ modulo $2n$ sends
$[x,e]$ to $[x,e+(x\bmod 2)]$ and preserves the residue modulo $n$.
It realizes the simultaneous toggle on the seeds, so it permutes
the shift tests up to reversal. The joint condition in \eqref{N}
is consequently unchanged.
\end{proof}

The restriction $n\ge4$ in Theorem~\ref{rank} is needed. For
$n=3$, take $X=(0,1,2)$ and $Y=(0,2,1)$. Toggling both path bits
changes both outgoing functions by the bit sequence $(0,1,0)$
in their respective orders. For $d=1$ the changes
$\partial_d A$ are $1$ on ascents and $0$ on descents in $X$,
whereas $\partial_d B$ is $0$ on ascents and $1$ on descents in $Y$.
Thus \eqref{opposite} holds, also for $d=-1$ by reversing both
comparisons. With $S=0$ the suffix formulas give a nonzero kernel
element. Conversely the diagonal entries force $S=0$ and one
opposite comparison forces the two path changes to agree, so
the rank in this example is $2$.

\subsection{Other abelian groups}
The cyclic notation above makes the formulas directly executable.
The same results hold throughout the abelian class of
Theorem~\ref{conversethm}.

\begin{corollary}\label{abel}
Let $n\ge2$, let $G$ be abelian of order $2n$ with unique involution $\rho$, and
let $Q=G/\langle\rho\rangle$. The component formulas and the
$3n-2$ tests of Theorem~\ref{matrix} hold for basic terraces of $Q$
using the coordinates below. For $n\ge4$ the kernel of the linear
part of the mixed map is naturally isomorphic to
$\operatorname{Hom}(Q,\F)$. The linear part therefore has the rank given in
Theorem~\ref{rank}.
\end{corollary}
\begin{proof}
The Sylow $2$-subgroup of $G$ is cyclic, so $Q$ has at most one
involution. Take one representative $d$ from each nonzero unsigned
class $\{d,-d\}$ of $Q$. These $m=\lfloor n/2\rfloor$ classes index
the masks. A basic terrace lists $Q$ starting at $0$, with each
class occurring as a step as many times as its size.

Choose a section $j:Q\to G$ with $j(0)=0$ and
$j(-x)=\rho-j(x)$ for $x\ne0$. For $x\ne -x$ choose either lift of $x$ and
use the prescribed value at $-x$. These lifts represent the two
different unsigned classes above $\{\pm x\}$. If $x$ has order two,
either lift has double $\rho$ by uniqueness of the involution in $G$. In particular
$\{j(t):t\ne0\}$ meets each unsigned class of $G\setminus\{0,\rho\}$
exactly once. Use $[x,e]=j(x)+e\rho$. For a step $x\to y$ of
class $\{\pm d\}$ with $d\ne-d$, let $\varepsilon(x,y)$ be the bit for which
\[
 j(y)-j(x)\in\{\pm(j(d)+\varepsilon(x,y)\rho)\}.
\]
For $d=-d$ set $\varepsilon(x,y)=0$. Replace the indicator in
\eqref{bits} by $\varepsilon(x,y)$. Then the lifted difference has class
$\{\pm(j(d)+z\rho)\}$, since its endpoint bits sum to $z+\varepsilon(x,y)$.
For a self-inverse class both choices give the same unsigned difference
and the bit chooses the endpoint. This proves the encoding.
Replace the carry in \eqref{carry} by the bit $\gamma$ defined by
$j(x)+j(t)-j(x+t)=\gamma\rho$.

The within-family tests now use shifts $j(t)$ for $t\ne0$, and
the mixed tests use $j(t)$ for $t\in Q$. The path and fibre
equations of Theorem~\ref{matrix} involve only the two orders,
the translated bits and the signs. In particular \eqref{sign}
makes the sign depend only on the unsigned class in $Q$.
Thus the same equations apply.
In the rank proof the carries cancel, and the subgroup argument
again gives $|L|=1$ or $n$. In the first case all translations
act by rotations of one cyclic order. The faithful translation
group of size $n$ must then contain the successor rotation, making
all steps equal, impossible for $n\ge4$. Thus $A=B$ is a character
$Q\to\F$ and $S=0$. Conversely every such character $\chi$
is realized by the automorphism $g\mapsto g+\chi(\bar g)\rho$ of $G$,
where $\bar g$ is the image of $g$ in $Q$. It changes the two
outgoing bits by $\chi$ and makes $F_t$ constant for every $t$.
The character space has dimension $0$ for odd $n$ and $1$ for
even $n$ by the cyclic Sylow $2$-subgroup property.
\end{proof}

\section{The obstruction and the optimum at order 54}\label{small}
We first impose the within-family conditions, which are necessary
for perfection. We then remove them in order to determine the
optimum among all one-factorizations with the stated symmetry.

\begin{theorem}\label{obs}
For $p=3,5,7,11,13$, the numbers of isomorphism classes of
perfect one-factorizations of $K_{4p+2}$ admitting $H_p$ are,
respectively, $2,1,1,1,0$. Among the lifts over $\Z_{26}$
satisfying condition~1 of Proposition~\ref{criterion}, the maximum
number of compatible pairs of factors is $1326$.
\end{theorem}

\begin{proof}[Proof by finite enumeration]
By Theorem~\ref{conversethm}, we need only consider pairs of
seeds over $\Z_{2p}$. For an odd prime $p$ normalize a seed passing condition~1 as follows.
Its star mate $u$ is the outgoing vertex over the last residue of
the path in Lemma~\ref{encoding}, so $u\not\equiv0\pmod p$.
Summing the finite endpoints modulo two gives
\[
 p-u\equiv\sum_{d=1}^{p-1}d=\frac{p(p-1)}2\pmod 2.
\]
Indeed a sum of two endpoints is congruent to their unsigned
difference modulo two. Multiplication by a unit modulo $2p$ thus
normalizes the terminal residue to $1$ modulo $p$, with the actual
star mate uniquely determined by parity. To normalize a pair we apply
a common multiplier to both seeds to normalize the first, permuting
the sign classes accordingly. For the second seed we must allow every
normalized seed times every one of the $p-1$ units. All $2^{(p-1)/2}$
sign masks remain possible. We keep ordered pairs, including equal
seeds, and make no further identifications.

To test the projected paths, regard each near-matching as a
permutation fixing the missed point and interchanging the ends of
its edges. Two such matchings with distinct missed points form a
Hamilton path precisely when their product is a single cycle.
Indeed, their union consists of a path and possibly alternating
cycles. On the path the product runs through alternate vertices in
one direction and returns through the others. Each additional
component is invariant.

The enumeration proceeds as follows.
\begin{enumerate}
\item Generate permutations of $\Z_p$ starting at $0$ and ending
at $1$. Discard a prefix when an unsigned length occurs three times.
\item For each remaining permutation, use \eqref{bits} with all
$2^{(p-1)/2}$ choices of the vector. Retain a seed $P$ if the test
for $P$ and $P+t$ succeeds for every $1\le t<p$.
\item For each ordered pair $(P,Q)$ of retained seeds, each unit
$a$ modulo $2p$ and each sign set $S$, take $P_0=P$, $P_1=aQ$.
The score of this trial is the number of $0\le t<p$ for which
$A_0\cup B_t$ is a Hamilton cycle. A trial succeeds if its score
is $p$.
\end{enumerate}
In a completed permutation no length occurs more than twice, so
every length occurs twice. Lemma~\ref{encoding} accounts for the
comparison with $I$ and the shift $p$ is automatic as proved in
Theorem~\ref{matrix}. The remaining tests are exactly those of
Proposition~\ref{criterion}. Table~\ref{tab:small} counts terraces before lifting,
seed assignments before the shifts, retained seeds (the pool), trials of
ordered seeds with multipliers and signs, and successful trials.

\begin{table}[ht]
\centering
\caption{Enumeration of normalized data before identifying isomorphic
outputs. The pool consists of single seeds.}\label{tab:small}
\begin{tabular}{rrrrrr}
\toprule
$p$ & Terraces & Assignments & Pool & Trials & Successes\\
\midrule
 3&1&2&2&16&4\\
 5&3&12&4&256&2\\
 7&12&96&2&192&2\\
11&4\,116&131\,712&44&619\,520&2\\
13&138\,066&8\,836\,224&168&21\,676\,032&0\\
\bottomrule
\end{tabular}
\end{table}

For the computation in Table~\ref{tab:small} we use the parity of the index in $\Z_{2p}$ as second coordinate over
$\Z_p$. This is equivalent to \eqref{bits} since $d$ and $p-d$
have opposite parities. We stop the mixed tests at the first
failure for a trial. As an independent check, multiplying the pool
sizes by $p-1$ gives $16,12,440,2016$ for $p=5,7,11,13$,
respectively. These are exactly the counts of individual even starters of Pike
and Shalaby \cite[Table~2]{PS} for orders $12,16,24,28$.

For $p=13$ we also enumerate the whole pool directly from the pairs. The star mate is now $1$. Start with unused
vertices $\{2,\dots,25\}$ and available lengths $\{1,\dots,12\}$.
Pair the least unused vertex with each other unused vertex at an
available length in $\Z_{26}$, then remove both vertices and that
length and recurse. Each normalized seed appears once since the
least unused point has a unique partner in any completion. There
are $16\,724\,608$ completions, of which $8\,836\,224$ pass the
comparison with $I$. After testing shifts $1,\dots,12$ the successive
counts are
\[
\begin{gathered}
3\,667\,280,\ 1\,443\,668,\ 574\,370,\ 230\,106,\ 91\,684,\ 36\,452,\\
14\,534,\ 5\,898,\ 2\,404,\ 952,\ 370,\ 168 .
\end{gathered}
\]
The sorted lists of $168$ surviving seeds from the two calculations
are identical. In the second calculation we score every trial in full.
Of the $168^2\cdot12\cdot64=21\,676\,032$ trials, exactly $68$
score $12$ and none scores $13$. For each residue $t$ modulo $13$,
exactly $26\cdot2=52$ pairs $(A_i,B_j)$ have $j-i\equiv t\pmod{13}$.
The maximum number of compatible pairs under condition~1 is therefore
$\binom{53}{2}-52=1326$. 
For a further check we reconstruct the terraces
from the pool and perform $21\,676\,032\cdot13=281\,788\,416$
binary nonsingularity tests using \eqref{M}. The counts for scores $0,1,\ldots,13$ are, in order,
\[
\begin{gathered}
285\,380,\ 1\,459\,124,\ 3\,454\,002,\ 5\,016\,604,\ 4\,970\,536,\ 3\,561\,082,\\
1\,889\,828,\ 754\,014,\ 226\,524,\ 49\,900,\ 8\,010,\ 960,\ 68,\ 0 .
\end{gathered}
\]
They agree term by term with the direct component calculation.

It remains to pass from successful trials to isomorphism classes.
Write a normalized trial as $(P,Q,a,S)$, meaning that the seeds
are $P,aQ$ and $S$ is the sign set. Let $\Delta$ be the set of
nonzero unsigned classes modulo $p$. By the sufficient direction of
Lemma~\ref{isom}, the following involution preserves isomorphism type.
\[
 (P,Q,a,S)\longmapsto
 (Q,P,a^{-1},a^{-1}(\Delta\setminus S)).
\]
Indeed we exchange the families and multiply by $a^{-1}$.
A fixed trial would have $a^2=1$ modulo $2p$, hence $a=\pm1$,
acting trivially on $\Delta$. No subset of $\Delta$ equals its
complement. Thus the two successes at each of $5,7,11$ give a
single class. At $p=3$ there are at most two classes. To see that both occur,
take $S=\varnothing$ and use the seeds
\[
 U=\{\{1,2\},\{3,5\},\{4,6\}\},\qquad
 V=\{\{1,5\},\{2,3\},\{4,6\}\},
\]
where $6$ denotes $\Star$. The pairs $(U,U)$ and $(U,V)$ give
perfect one-factorizations with $(h_*,b_*)=(7,78)$ and $(5,9)$,
respectively, by the test in Section~\ref{cert}. These are two of
the $23$ classes at order $14$ enumerated by Dinitz and Garnick
\cite{DG} without the group restriction. At order $22$ our perfect
case is also within the scope of the catalogue for group order
greater than six reported in \cite[Section~1]{IT}.
\end{proof}

\begin{proof}[The maximum and the least prime in Theorem~\ref{sharp}]
Theorem~\ref{obs} proves the least-prime assertion. A
one-factorization of $K_{54}$ admitting a group of order $52$
with multiple involutions and having fewer than $26$ incompatible
pairs would, by Theorem~\ref{nonab}, be perfect and admit
$H_{13}$. This contradicts Theorem~\ref{obs}. Thus the number of
compatible pairs is at most $\binom{53}{2}-26=1352$.

For equality take $G=\Z_{26}$, $S=\{3\}$ and the following seeds.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
$P_0$&$(1,\Star), (2,6), (3,5), (4,10), (7,18), (8,25), (9,21),$\\
&$(11,16), (12,20), (13,23), (14,15), (17,24), (19,22)$\\
$P_1$&$(1,11), (2,16), (3,25), (4,7), (5,22), (6,8), (9,14),$\\
&$(10,17), (12,20), (13,24), (15,21), (18,19), (23,\Star)$\\
\end{tabular}
\end{center}
Each list is a seed. Proposition~\ref{criterion} gives the partition
and the action of $H_{13}$. The incompatible pairs are exactly
\[
 \{A_i,A_{i+7}\}\qquad(i\in\Z_{26}).
\]
Indeed the period test of Section~\ref{cert} gives $27$ for all
representatives except $(A_0,A_7)$. For this pair the components
have lengths $8$ and $46$. The shorter cycle is
$(8,20,24,40,9,21,25,41)$. Translation gives exactly $26$
incompatible pairs. This proves equality, and Corollary~\ref{equal}
gives the assertion on the full group of every extremal example.
\end{proof}

In this last example all mixed pairs are compatible. The loss of
$26$ pairs is confined to one family. If both projected families
are required to be perfect, a single failed mixed test costs $52$
pairs. This explains the two different optima. Theorems~\ref{main}
and~\ref{obs} decide existence under $H_p$ for every odd prime
$p\le19$. For which primes $p>19$ with $2p+1$ composite does
$K_{4p+2}$ have a perfect one-factorization admitting $H_p$?

\section{Compatible pairs at orders 46 and 54}\label{spectra}
\subsection{The possible numbers}
Write $c(\mathcal F)$ for the number of compatible unordered pairs
of factors. Thus $c(\mathcal F)+b(\mathcal F)=p(8p+2)$ at order
$4p+2$. Theorem~\ref{nonab} excludes one multiple of $p$ near the upper
end of the range. There is also a restriction at the lower end,
for which no assumption on the number of involutions is needed.

\begin{lemma}\label{low}
Let $p\ge5$ be prime. If a one-factorization $\mathcal F$ of
$K_{4p+2}$ admits a group $H$ of order $4p$, then
$p\mid c(\mathcal F)$ and $c(\mathcal F)\ne p$.
\end{lemma}
\begin{proof}
Let $P\le H$ have order $p$. The number $f$ of vertices fixed by
$P$ is congruent to $2$ modulo $p$. As in the proof of
Theorem~\ref{nonab}, $f$ is even and exactly $f-1$ factors
are fixed by $P$. These factors restrict to disjoint perfect
matchings on the nonempty complement of the fixed set. Thus
$f-1\le4p+2-f-1$, so $f\le2p+1$. It follows that $f=2$.
Only one factor is fixed. Since $p$ is odd, $P$ acts freely on
unordered pairs of distinct factors. This proves divisibility.

Suppose that $c(\mathcal F)=p$. The compatible pairs form one
$P$-orbit. As edges on the set of factors they form a star, a
matching or a $p$-cycle, according as an edge meets the fixed
factor, joins distinct nontrivial orbits or lies within one such
orbit. In the last case a nonzero step generates $\Z_p$. In
particular there is no triangle.

Take a compatible pair $\{F,J\}$. Its orbit under $H$ also has
size $p$, so its stabilizer has order four and acts faithfully
on the Hamilton cycle $F\cup J$. The rotation subgroup of the
cycle has order $4p+2$. Hence the stabilizer consists of the
identity, the half-turn and two reflections. The two reflections
differ by the half-turn, which has odd step $2p+1$, so one of
them, say $s$, fixes two vertices. It interchanges $F$ and $J$
by interchanging the two edges incident with a fixed vertex.

The unique factor $E$ fixed by $s$ consists of the pair of fixed
vertices and the transpositions of $s$. Hence $s$ preserves every
edge of $E$ setwise and preserves the vertex set of each component of $E\cup F$.
If there were two or more components, no edge of $J=s(F)$ could
join them, contrary to the connectedness of $F\cup J$. Thus
$E\cup F$ and its image $E\cup J$ are Hamilton cycles. This gives
the forbidden triangle.
\end{proof}

\begin{proof}[The two sets in Theorem~\ref{sharp}]
Lemma~\ref{low} leaves only multiples of $p$ other than $p$.
Theorem~\ref{nonab} excludes $b(\mathcal F)=p$, and
Section~\ref{small} also excludes $b(\mathcal F)=0$ for $p=13$.
This gives the claimed inclusions from left to right.

For the reverse inclusions Appendix~\ref{app:spectrum} gives
one pair of seeds and a sign set for each of the $89$ and $104$
values, respectively. A row with entries $k,w,P_0,P_1$ has
$k=c(\mathcal F)/p$ and $w=\sum_{d\in S}2^{d-1}$.
Each word pairs the points other than $0$ and has the finite
lengths $1,\ldots,p-1$ once each. Thus Proposition~\ref{criterion}
gives a one-factorization admitting $H_p$ for each row.

For completeness, to check the counts, form the factors by
\eqref{edges}. For each unordered pair $F,J$, start with any one vertex and
repeatedly adjoin both mates of every vertex present until the
set stops growing. Count the pair precisely
when this gives all $4p+2$ labels. We checked the seeds, the edge partitions and all $231\,422$ pairs in this way. The counts divided by $p$ are
$0,2,\ldots,88,90$ for $p=11$ and $0,2,\ldots,104$ for $p=13$,
where both ranges beginning at $2$ increase by one.
\end{proof}

The strict inequality in Theorem~\ref{nonab} is sharp. In
Appendix~\ref{app:spectrum} the rows $(k,w)=(87,6)$ and $(103,47)$, respectively, give
$b=3p$. In each case the incompatible pairs are exactly
$\{D,A_i\}$ for $0\le i<2p$ and $\{A_i,A_{i+p}\}$ for
$0\le i<p$. Thus the two contributions in the count following
\eqref{anti} can occur together with no further loss.

\subsection{The two projections for \texorpdfstring{$2n$}{2n} incompatible pairs}
We next determine which data must be counted to classify the
maximizers at order $54$. The description works for every $n\ge2$ with $H=H_n$.
For prime $n\ge5$ this covers all groups in Theorem~\ref{nonab}.
The star kernel is cyclic by the observation following Theorem~\ref{conversethm}. Use $G=\Z_{2n}$ and the coordinates of Section~\ref{lift}.
In place of two seeds take two near-matchings $P,Q$ on $\Omega$,
both missing $0$, with no opposite edge. Give each edge a bit,
called its layer difference. For an edge $\{x,y\}$ of the first
or second matching, respectively, put $q=0$ or $1$. If its bit is
$s$, use the two edges
\[
 \{\phi_q(x,i),\phi_q(y,i+s)\}\qquad(i\in\F).
\]
Keep the bridges at $0$, all translates and $D$ as before. Denote
the resulting factors by $A_j,B_j,D$. Give the two star edges bits
$0,1$, respectively. A shift $t$ \emph{fails} for $P$ if the
multigraph $P\cup(P+t)$ is not a Hamilton path, and similarly for $Q$.

\begin{proposition}\label{balanced}
Let $n\ge2$. Up to isomorphism, the one-factorizations
of $K_{4n+2}$ admitting $H_n$ with $b(\mathcal F)=2n$ are precisely
the above constructions satisfying the following conditions.
\begin{enumerate}
\item $I\cup P$ and $I\cup Q$ are Hamilton paths. Among
$1\le t<n$ exactly one shift fails for $P$ and none fails for $Q$.
\item $Q$ is a seed. Let $b_d$ be the bit of its edge of unsigned
length $d$ in $\Z_{2n}$, $1\le d<n$. In $P$ the numbers of edges
of length $d$ with bits $0$ and $1$ are $b_d$ and $1-b_{n-d}$,
respectively.
\item $A_0\cup B_j$ is a Hamilton cycle for $0\le j<n$.
\end{enumerate}
If $Q$ is a seed and the multiplicities $m_d$ of lengths in
$P$ satisfy $m_d+m_{n-d}=2$ for $1\le d<n$, then there are
$2^{\lfloor n/2\rfloor}$ choices of the
finite edge bits satisfying condition~2.
\end{proposition}
\begin{proof}
Suppose first that $b(\mathcal F)=2n$ under the group hypothesis.
By Corollary~\ref{equal} the full group
is $H_n$. Use the translation subgroup $G$ fixing the stars and
let $\tau$ be the outside involution fixing the family of nonisolated
vertices of $\mathcal B$ pointwise. The action on the finite vertices
is regular by Theorem~\ref{nonab}. Since $D$ is
compatible with every other factor, the reflection argument of
Theorem~\ref{conversethm} gives the unique bridges and the two
projections, using $\tau$ and $R\tau$, respectively. The star-edge
bits must differ to cover both possible layer differences at the stars.
Interchanging just the stars if necessary makes the first bit zero.

The path argument in Proposition~\ref{criterion} works with the
individual edge bits, retaining parallel edges in a projected
union. Compatibility with $D$ gives the two paths through $I$,
excluding opposite edges. Corollary~\ref{equal} gives exactly
one failed unsigned shift in the first family and none in the
second. In particular, two edges of $Q$ cannot have the same
length, since a nonzero translate would then give a common edge.
Thus $Q$ is a seed. All mixed pairs are compatible.

For a fixed physical length $d$ in $\Z_{2n}$, the edges in the
same layer form one type, and those joining different layers
form another. A projected edge and all its translates cover one
whole type once, since its two lifts use both choices of initial
layer and its translation orbit has size $2n$. In the first family
the length is unchanged. In the second it is unchanged for bit $0$
and changes from $n-d$ to $d$ for bit $1$. Thus the second family
covers the two types at length $d$ with multiplicities $1-b_d$
and $b_{n-d}$. The complementary multiplicities in the first
family are exactly those of condition~2.

Conversely this count gives the partition at each physical length.
The bridges, $D$ and the star edges account for the remaining
edges as in Proposition~\ref{criterion}. Translations and the
layer swap preserve the factorization, and the same reduction
to $n$ mixed tests applies. The shift $n$ works in either family
by the two paths along the contracted order in the proof of
Theorem~\ref{matrix}, which requires only the path through $I$.
Each failed shift $t$ with $1\le t<n$ gives exactly the $2n$
distinct pairs $\{A_i,A_{i+t}\}$. This proves sufficiency.

Let $m_d$ be the number of finite edges of length $d$ in $P$.
In ordinary integers we have
\begin{equation}\label{balance}
 m_d=1+b_d-b_{n-d},\qquad m_d+m_{n-d}=2 .
\end{equation}
Conversely, given $Q$ a seed and $m_d+m_{n-d}=2$ for all $d$,
consider each pair $\{d,n-d\}$ with $d<n/2$. If both
occur once in $P$, their bits must agree and the two bits in $Q$
are their complements. If one length, say $e$, occurs twice, its copies take opposite
bits in either order and $b_e=1$, $b_{n-e}=0$. Thus for $d<n/2$ there are two choices per pair of lengths.
If $n$ is even, $m_{n/2}=1$ and its bit in $P$ is $1-b_{n/2}$.
In this case there is one further independent choice.
\end{proof}

Let $r$ denote the number of lengths occurring twice in $P$.
The case $r=0$ gives precisely the construction of
Section~\ref{lift} within the present class, allowing an exchange of the
two families as in Lemma~\ref{isom}. Repeated lengths
force short cycles in every incompatible pair.

\begin{corollary}\label{fourcycles}
For the factorizations in Proposition~\ref{balanced} the number of four-cycles in the
union of an incompatible pair is at least $r$ and is congruent to
$r$ modulo two.
\end{corollary}
\begin{proof}
Let $t$ be the failed shift. Two edges of length $d$ written
$\{x,x+d\}$ and $\{y,y+d\}$ force failure at the unsigned shift
$\delta_{2n}(x,y)$, since one edge translates to the other. This
shift cannot be $n$ and must therefore be $t$. Exactly one of
the two edges translates to the other by $+t$, since $2t\ne0$
in $G$. Thus $P\cup(P+t)$ has exactly $r$ two-edge cycles.
The star edges cannot coincide. Each two-edge cycle lifts to a
four-cycle since the two bits are opposite. Any longer projected
cycle lifts to two cycles of its own length or to one of twice its
length, according as the sum of its bits is zero or one in $\F$.
The path between the two missed points has even length and lifts
with the bridges to a cycle of length $2$ modulo four. Hence all
further four-cycles occur in pairs.
\end{proof}

\subsection{Counting the isomorphism classes}
\begin{theorem}\label{census}
For $p=5,7,11,13$ the numbers of isomorphism classes of
one-factorizations of $K_{4p+2}$ admitting a group of order $4p$
with more than one involution and having exactly $2p$ incompatible
pairs are $15,3,37,69$, respectively. For $p=13$, exactly $28$
classes are obtainable from two seeds as in Section~\ref{lift}.
\end{theorem}
\begin{proof}
Contract $I$ along the path $I\cup P$ starting at $0$, omitting
$\Star$. By \eqref{balance} the resulting order is a basic terrace
of $\Z_p$. Its terminal residue is nonzero. A common multiplier
on the two projections makes this residue $1$, uniquely since
reduction maps the units modulo $2p$ bijectively onto those modulo
$p$. Normalize $Q$ separately for listing purposes and restore
its relative multiplier in the trials.

There is no further identification. Indeed, by
Corollary~\ref{equal} an isomorphism normalizes the full group
$H_p$ and preserves the family of nonisolated vertices of
$\mathcal B$. The pointwise stabilizer of the stars is $G$, and
$\tau$ is the unique nonidentity element fixing every factor of
that family. Compose with a target automorphism to fix $(0,0)$.
As in the proof of Lemma~\ref{isom}, the finite action is then
$(x,i)\mapsto(ax,i)$ for a unit $a$. In particular the bridges
at $0$ in both families are preserved. The first star-edge bit
forces the stars to be fixed individually. The normalized terminal
residue of $P$ forces $a=1$. The two matchings and all edge bits
can now be read off uniquely, as can the relative multiplier of
$Q$. This also shows that $r$ is intrinsic.

Generate the normalized terraces as in Section~\ref{small}. Starting
at the outgoing point $p$ over $0$, choose either lift of each
successive residue as the arrival point and leave at its opposite.
At the end join the outgoing point to $\Star$. There are
$2^{p-1}$ assignments per terrace, since we now impose only the
sum in \eqref{balance}. Conversely the path recovers every choice.
Reject a partial assignment if repeated lengths force different
failed shifts or the shift $p$, by the proof of
Corollary~\ref{fourcycles}. Test shifts $1,\ldots,p-1$ by the
product of the mate permutations as in Section~\ref{small}.
Keep the lists with exactly one failure and with none for the
first and second projections, respectively.

For each pair from the two lists try every relative multiplier
and every choice of bits from Proposition~\ref{balanced}.
Keep a trial precisely when all $p$ mixed tests pass, using the
period of the product of the two mate maps at vertex $0$.
The counts are given in Table~\ref{tab:census}.
With list sizes $a$ and $b$, the number of trials is
$ab(p-1)2^{(p-1)/2}$.

\begin{table}[htb]
\centering\small
\caption{Enumeration for $2p$ incompatible pairs. The last two
columns count the classes according to the nonisolated part of
$\mathcal B$.}\label{tab:census}
\begin{tabular}{rrrrrrr}
\toprule
$p$ & $a$ & $b$ & Trials & Classes & $C_{2p}$ & $2C_p$\\
\midrule
5 &12&4&768&15&7&8\\
7 &26&2&2\,496&3&2&1\\
11&950&44&13\,376\,000&37&20&17\\
13&5\,680&168&732\,856\,320&69&35&34\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{9\baselineskip}
At $p=13$ the counts by $r$ are as follows.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$r$ &0&1&2&3&4&5&6\\
\midrule
First projections &2\,650&2\,308&598&108&16&0&0\\
Classes with $C_{26}$ &12&17&4&1&1&0&0\\
Classes with $2C_{13}$ &16&12&5&1&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
As a check, a second enumeration traces the paths directly
for all $138\,066\cdot 2^{12}=565\,518\,336$ assignments at $p=13$
without pruning by repeated lengths. Both lists agree entry by
entry. An independent check of the mixed comparisons starts with the bits on $Q$, reconstructs all
allowed assignments on $P$ and uses the even shifts, which represent
all residues modulo $p$. Starting from $A_0$, insert the edges of
$B_j$ with its bridge last, keeping track of the endpoints of each
path. A cycle closed before the last insertion is precisely the
obstruction to a Hamilton cycle. All four lists of successful trials
agree entry by entry. Appendix~\ref{app:reps} gives all successful trials at the four
orders. We reconstructed the factorizations and checked every
pair of factors. For each order even the multisets of $h(F,J)$ over
compatible pairs distinguish all the classes. This proves the
theorem and completes the proof of Theorem~\ref{sharp}.
\end{proof}

As an example, the unique class with $r=4$ at order $54$ is given
below. A superscript $+$ denotes bit $1$, and all unmarked edges
have bit $0$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$P$&$(1,\Star),(2,10)^+,(3,11),(4,16),(5,17)^+,(6,8),(7,9)^+,$\\
&$(12,19),(13,20)^+,(14,23),(15,25)^+,(18,22),(21,24)^+$\\[2pt]
$Q$&$(1,16),(2,18),(3,5)^+,(4,12)^+,(6,13)^+,(7,\Star)^+,(8,25)^+,$\\
&$(9,14),(10,24)^+,(11,17),(15,19)^+,(20,23),(21,22)$\\
\end{tabular}
\end{center}
The repeated lengths are $2,7,8,12$. The incompatible pairs are
$\{A_i,A_{i+1}\}$, each with cycle lengths $4,4,4,4,38$.

\Needspace{12\baselineskip}
\clearpage
\section{An application to connectivity graph codes}\label{code}
A binary connectivity graph code on $r$ vertices is a family of edge
sets of $K_r$ in which the symmetric difference of two distinct
members is connected and spanning. Projection onto the edges incident
with any fixed vertex is injective, since equal projections would
isolate that vertex in the difference. Thus the size is at most
$2^{r-1}$ \cite{AG}. Its minimum-distance graph joins words at the
least positive Hamming distance. Let $h(\Gamma)$ denote the smallest
host order of a connectivity graph code with minimum-distance graph
$\Gamma$. Write $\frac12 Q_r$ for the graph on the even-weight binary
vectors of length $r$ with adjacency at Hamming distance two.

The parameters of a binary linear code are its length, dimension
and minimum Hamming distance, in this order.

\Needspace{15\baselineskip}
\begin{corollary}\label{codes}
For $r=65,69,77$, respectively, there are binary linear connectivity
graph codes on $r$ vertices with parameters
\[
 [2080,64,64],\qquad[2346,68,68],\qquad[2926,76,76].
\]
Each code contains $\binom r2$ spanning trees, all Hamilton paths.
This is the maximum number of spanning trees in a connectivity graph
code on $r$ vertices, even without linearity. The minimum-distance graph is
$\frac12 Q_r$ and $h(\frac12 Q_r)=r$.
\end{corollary}
\begin{proof}
Apply the construction of Alon et al.~\cite[proof of Theorem~4, p.~384]{AG}.
Delete one vertex from the factors in Section~\ref{cert}, obtaining
$r$ disjoint matchings $N_i$ of size $(r-1)/2$. Any two form a
Hamilton path. Map an even set $J$ of indices to the union of its
matchings. Disjoint supports make this a linear injection, and each
nonzero word contains a Hamilton path. Its weight is $|J|(r-1)/2$.
Hence exactly the pairs of indices give trees. In any
connectivity code each vertex can be a leaf in at most $r-1$ words,
since the $r-1$ unit vectors are the only possible incident-edge projections for such words and each occurs at most once. Each tree contributes
at least two leaves, giving the upper bound. The minimum distance
occurs for index sets differing in two positions. This yields the
halved cube, whose $2^{r-1}$ vertices force host order at least $r$
by the same projection bound.
\end{proof}

\begin{corollary}\label{marked}
Up to relabeling the host vertices, deleting one vertex from the
factorizations in Table~\ref{tab:seeds} gives four classes of codes
for each of $r=65,69$ and two classes for $r=77$.
\end{corollary}
\begin{proof}
Recover the $N_i$ as the nonempty intersections of distinct minimum-weight
nonzero words, since two distinct pairs of indices share at most
one index and each index occurs as the common member of two pairs. Adjoin one new vertex and join it to the missed point of
each $N_i$. This recovers the original factorization with its deleted
vertex marked. Conversely, an isomorphism taking one marked vertex to
another induces a relabeling of the codes after deletion. Hence relabeling classes correspond exactly to
isomorphism classes of marked factorizations. Each of the five factorizations
in Table~\ref{tab:seeds} has two vertex orbits, giving the claimed counts.
\end{proof}

If arbitrary permutations of edge coordinates are allowed, all
these codes for a fixed $r$ are equivalent. Indeed the $r$ disjoint
blocks $N_i$ have the same size, so we may match the blocks and
then their individual coordinates.

\Needspace{10\baselineskip}
\clearpage
\section*{Funding}
This research was supported by the National Natural Science Foundation
of China (Grant No.~12671419) and by the Natural Science Foundation
of Shandong Province (Grant No.~ZR2024MA073). The funders had no role
in the design of the research, the collection, analysis or
interpretation of data, the preparation of the manuscript or the
decision to submit it for publication.

\section*{Declaration of competing interest}
No competing interests have been declared.

\section*{Computational data}
Table~\ref{tab:seeds} gives the data for the five perfect
one-factorizations. Appendix~\ref{app:spectrum} gives the $193$
witnesses for Theorem~\ref{sharp}, and Appendix~\ref{app:reps}
gives the $124$ representatives for Theorem~\ref{census}. The
exhaustive calculations are described in Sections~\ref{small}
and~\ref{spectra}.

\section*{Use of artificial intelligence}
OpenAI's ChatGPT was used to check arguments, search the literature, write and run the
verification programs, and draft and edit the manuscript.
The authors take responsibility for the content, accuracy,
originality and integrity of this work.

\Needspace{10\baselineskip}
\clearpage
\appendix
\section{Witnesses for the two spectra}\label{app:spectrum}
Each row gives the data for one value $c(\mathcal F)=pk$ in
Theorem~\ref{sharp}. The integer $w$ is $\sum_{d\in S}2^{d-1}$.
The last two entries describe the seeds in Section~\ref{lift}.

In both appendices a word of length $p$ specifies a matching on
$\{1,\ldots,2p\}$, where $2p$ denotes $\Star$. Read the letters as
integers, with $\mathtt{A}=1,\ldots,\mathtt{Z}=26$. At each letter,
pair the least unused point with the point specified by the letter
and remove both. For instance, the first three letters
$\mathtt{QSM}$ of the first seed below give
$\{1,17\},\{2,19\},\{3,13\}$. The point $0$ is always missed.

\subsection*{Order 46 \quad \texorpdfstring{$(p=11)$}{(p=11)}}
\begingroup
\setlength{\tabcolsep}{1.5pt}
\noindent
{\fontsize{9}{11.1}\selectfont\ttfamily
\begin{tabular*}{.477\linewidth}[t]{@{\extracolsep{\fill}}rrll@{}}
\toprule
$k$ & $w$ & $P_0$ & $P_1$\\
\midrule
0 & 15 & QSMHRTJKVUP & BENJUORPVST \\
2 & 15 & MEJUGNQTVSR & BEHOMPRUVST \\
3 & 15 & PJDKOITVQSU & BEGPUQNRVST \\
4 & 15 & MDITGQNSVRU & BEGMPUSQVRT \\
5 & 15 & CGMFRPNSVUT & BEHMQNRTVUS \\
6 & 15 & JFMKUIPVQTS & BEGPUNRQVTS \\
7 & 15 & JEGKNMSVUQT & BEGMQSROVTU \\
8 & 15 & DGUONJPTVSR & BEGMQOTSVRU \\
9 & 15 & MDRUSOINPVT & BEGMQORUVST \\
10 & 15 & HCJRNIUVQTS & BEGMQUPSVRT \\
11 & 15 & CPNISJOQVRU & BEGMQURPVTS \\
12 & 15 & KIFEOMSVTRU & BEGNOSPTVRU \\
13 & 15 & CURKOQMPNVT & BEGMRQSOVTU \\
14 & 15 & SRDNKJTPVUQ & BEHKPSQVUTR \\
15 & 15 & THMKSGROVPU & BEGORMQSVTU \\
16 & 15 & SOHPMGKQVTU & BEHTPSQNVRU \\
17 & 15 & HROFIUMTVSQ & BEGSPUOQVTR \\
18 & 15 & RTJEOMPUNVS & BERUTMSPOVQ \\
19 & 15 & ONGQHUKPVRT & BEIUQPNTVSR \\
20 & 15 & THMKSGROVPU & BIMSKQJVURT \\
21 & 15 & UEHMTNSPOVR & BFHSNUPTVRQ \\
22 & 15 & NQETJSIPVUR & BERUTMSPOVQ \\
23 & 15 & TCUQMPJOSVR & BGPUOKNRVTS \\
24 & 15 & ICJQKTOVPRU & BIMSKQJVURT \\
25 & 15 & JPRHOKIVSQU & BFHSNUPTVRQ \\
26 & 15 & RTDSOMJPUVQ & BERUTMSPOVQ \\
27 & 15 & SNIFJOQRVPU & BGPUOKNRVTS \\
28 & 15 & EOHKPUJVSQT & BIMSKQJVURT \\
29 & 15 & BGFRTNQSVPU & BFHSNUPTVRQ \\
30 & 15 & PFQIKTRMVOU & BERUTMSPOVQ \\
31 & 15 & CGKNITRVSPU & BGPUOKNRVTS \\
32 & 15 & MDIRGONSVUT & BIMSKQJVURT \\
33 & 15 & UIQTOSHMPVR & BFHSNUPTVRQ \\
34 & 15 & BHFNMPRUVST & BERUTMSPOVQ \\
35 & 15 & OETJRKUPVNS & BGPUOKNRVTS \\
36 & 15 & PKUTJIORVNS & BIMSKQJVURT \\
37 & 15 & NTFRUSIQPVO & BFHSNUPTVRQ \\
38 & 15 & EHRQNJUPVOT & BERUTMSPOVQ \\
39 & 15 & REMJTKQPVOU & BGPUOKNRVTS \\
40 & 15 & CJSRGTMPVQU & BIMSKQJVURT \\
41 & 15 & OTRPJGUKVSQ & BFHSNUPTVRQ \\
42 & 15 & IDSOUPMKVRT & BERUTMSPOVQ \\
43 & 15 & OERFPMSKVTU & BGPUOKNRVTS \\
44 & 15 & PSUGOTJRQVN & BIMSKQJVURT \\
45 & 15 & TPHJQMKRVOU & BFHSNUPTVRQ \\
\bottomrule
\end{tabular*}}\hfill
{\fontsize{9}{11.1}\selectfont\ttfamily
\begin{tabular*}{.477\linewidth}[t]{@{\extracolsep{\fill}}rrll@{}}
\toprule
$k$ & $w$ & $P_0$ & $P_1$\\
\midrule
46 & 15 & KRTQIMUJVOS & BERUTMSPOVQ \\
47 & 15 & EHKPMJRVSQU & BGPUOKNRVTS \\
48 & 15 & HEPJNIUVQTS & BIMSKQJVURT \\
49 & 15 & PJDKOITVQSU & BFHSNUPTVRQ \\
50 & 15 & SOHPMGKQVTU & BERUTMSPOVQ \\
51 & 15 & SCTMIQUORVP & BGPUOKNRVTS \\
52 & 15 & PJDKOITVQSU & BIMSKQJVURT \\
53 & 15 & ITRPFMUONVS & BFHSNUPTVRQ \\
54 & 15 & BGFRTNQSVPU & IGUVKPOSMQT \\
55 & 15 & HCIURONTVPS & BGPUOKNRVTS \\
56 & 15 & MHEKTJRVSPU & OIGQJRKNSVU \\
57 & 15 & ITJGUSRPVNQ & BGVMSOUPNQT \\
58 & 15 & NHOSJIUMVTR & KQFHMTOLVUS \\
59 & 15 & HOUIGRMSVTQ & BGPUOKNRVTS \\
60 & 15 & JEGKNMSVUQT & NJMSKILVPUT \\
61 & 15 & QKOHMUJNVRT & COIMRNLVQSU \\
62 & 15 & CHNRMJQOVUT & CVMUIQORLST \\
63 & 15 & SKETPUOJVRQ & CGVUROQNTMS \\
64 & 15 & JIQUGRKVSOT & QUGMJNOSLVT \\
65 & 15 & NCIUHQROVTS & RKFLTMJUVSQ \\
66 & 15 & ONSUHJPKVTR & IFHPUNSLOTV \\
67 & 15 & FKGTMJSVURQ & EVQMGJUPSTR \\
68 & 15 & PHUMOKIRVQT & OKMHJINRVSU \\
69 & 15 & CEJMTRNSVPU & BGPUOKNRVTS \\
70 & 15 & BGJTNQSPVOU & RKFLTMJUVSQ \\
71 & 15 & BFIQPNROVTU & BGPUOKNRVTS \\
72 & 15 & EHJQPONMVUT & RKFLTMJUVSQ \\
73 & 15 & GIUESPTNVRQ & IFHPUNSLOTV \\
74 & 15 & GTJFMQSPVOU & EVQMGJUPSTR \\
75 & 15 & BIUQSNPMOVT & EVQMGJUPSTR \\
76 & 15 & DSPOHUJRVQT & CVMUIQORLST \\
77 & 15 & HNSQMJIPVRU & BGPUOKNRVTS \\
78 & 15 & BHMKPJQVUST & QIELRPMVNSU \\
79 & 15 & PSUQHROJMVT & MQGUFVORTNS \\
80 & 15 & IGPFURKVTQS & MHJGSKRNPUV \\
81 & 15 & JNDHKOPVSUT & MHJGSKRNPUV \\
82 & 15 & FIOEMUNSVRT & QUGMJNOSLVT \\
83 & 15 & SKHGTNUPVOR & GJLFOVPNRUT \\
84 & 15 & JIQNUGMOVST & MQGUFVORTNS \\
85 & 15 & QURPINHSMVT & SRHGONKVUTQ \\
86 & 15 & PFKQUJMSVOT & UEJRPMITQVS \\
87 & 6 & GCMTHURPVQS & ITFUQPNKSOV \\
88 & 6 & GIFRQJTVNSU & OQPFKJMUVRT \\
90 & 31 & BGPUOKNRVTS & BGPUOKNRVTS \\
\bottomrule
\end{tabular*}}\par
\endgroup
\clearpage
\subsection*{Order 54 \quad \texorpdfstring{$(p=13)$}{(p=13)}}
Here $\mathtt{Z}$ represents $\Star$. For instance, in the first row
$w=47=1+2+4+8+32$, so $S=\{1,2,3,4,6\}$.
The rows with $k=102,103,104$ give $1326,1339,1352$ compatible
pairs, respectively.
\par\medskip
\begingroup
\setlength{\tabcolsep}{1.5pt}
\noindent
{\fontsize{8.8}{10.9}\selectfont\ttfamily
\begin{tabular*}{.477\linewidth}[t]{@{\extracolsep{\fill}}rrll@{}}
\toprule
$k$ & $w$ & $P_0$ & $P_1$\\
\midrule
0 & 47 & ZILJUNSWMRTVY & ZCFHRYOTXSVWU \\
2 & 47 & ZCTXJYSUMQWRV & ZCFHNRVQWUYTX \\
3 & 47 & ZEOXNLRTQMYWV & ZCFHNTXUQSWYV \\
4 & 47 & ZEKJVXOWPRYSU & ZCFHLSRVYWUTX \\
5 & 47 & ZGMLSIYQVOTXW & ZCFHMTRYVSXWU \\
6 & 47 & ZFRMLWJOYSXTV & ZCFHLTRWSXVYU \\
7 & 47 & ZELTJRIWOUVYX & ZCFHLRVSXTYWU \\
8 & 47 & ZHXPWJIVUTQYS & ZCFHLTVRUXSYW \\
9 & 47 & ZDGTVKURQNXWY & ZCFHLRUSYXVTW \\
10 & 47 & ZCHVTLSPMYWXU & ZCFHLRUWSVYTX \\
11 & 47 & ZELTMKVNYWQXU & ZCFHLRTWSYVXU \\
12 & 47 & ZDGSWKPRQXTYV & ZCFHLRVSWYUTX \\
13 & 47 & ZDUKRWISQPYVX & ZCFHLRTVYUSXW \\
14 & 47 & ZHNTSILKVWRXY & ZCFHLSRVYTXWU \\
15 & 47 & ZCRJMKXTOVYWU & ZCFHLRVUXTSWY \\
16 & 47 & ZFIERXLWUSVYT & ZCFHLRVSXUYTW \\
17 & 47 & ZCMXKONYVWSUT & ZCFHLSRWVYUTX \\
18 & 47 & ZGLFTNSXOUWRY & ZCFHLSRWTYXVU \\
19 & 47 & ZFQULWPTKOSXY & ZCFHLSUWTRXVY \\
20 & 47 & ZHYRVIOKWTXUS & ZCFINSOWVUYTX \\
21 & 47 & ZHTEVRWOMSQXY & ZCFHLSVRXTWYU \\
22 & 47 & ZDTHNUJPWSYXV & ZCFNQWMXPTVUY \\
23 & 47 & ZDYOTXKQUSNVW & ZCFHLUTSXRVYW \\
24 & 47 & ZIOGWHUQPVXSY & ZCGNPWKXTRVUY \\
25 & 47 & ZDVSIHOUTXRYW & ZCFISXYRUPVTW \\
26 & 47 & ZHNPWYXMKVTSU & ZCFNQWMXPTVUY \\
27 & 47 & ZGUKHOXTNYVRW & ZCJQWVPLUOSYX \\
28 & 47 & ZGRUQYKSLNWVX & ZCGNPWKXTRVUY \\
29 & 47 & ZFWMONJXYTURV & ZCFISXYRUPVTW \\
30 & 47 & ZEDRVJOUSQWXY & ZCFNQWMXPTVUY \\
31 & 47 & ZCHPLYUQTWSRX & ZCJQWVPLUOSYX \\
32 & 47 & ZHGOQXKSVNWUY & ZCGNPWKXTRVUY \\
33 & 47 & ZDNMRXIQOVUYW & ZCFISXYRUPVTW \\
34 & 47 & ZEMYNPVXQORTW & ZCFNQWMXPTVUY \\
35 & 47 & ZGLFMOWPUYRVX & ZCJQWVPLUOSYX \\
36 & 47 & ZFHGSQYURNXWV & ZCGNPWKXTRVUY \\
37 & 47 & ZIETWUPYQONVX & ZCFISXYRUPVTW \\
38 & 47 & ZHRKNPIVQUSWY & ZCFNQWMXPTVUY \\
39 & 47 & ZIREJWNYQUXSV & ZCJQWVPLUOSYX \\
40 & 47 & ZGIENVYRPWXTU & ZCGNPWKXTRVUY \\
41 & 47 & ZCTHYXUPOWRVS & ZCFISXYRUPVTW \\
42 & 47 & ZINYUXPLVQOSW & ZCFNQWMXPTVUY \\
43 & 47 & ZEDMOXWUTQPVY & ZCJQWVPLUOSYX \\
44 & 47 & ZFERVXJNSUTYW & ZCGNPWKXTRVUY \\
45 & 47 & ZCOGJTQNUWVYX & ZCFISXYRUPVTW \\
46 & 47 & ZENKXPJSRYTUW & ZCFNQWMXPTVUY \\
47 & 47 & ZIFNVOTYPRQUX & ZCJQWVPLUOSYX \\
48 & 47 & ZESYONLTVQURX & ZCGNPWKXTRVUY \\
49 & 47 & ZIEVTPNYOQWSX & ZCFISXYRUPVTW \\
50 & 47 & ZFXGOYQUWSNVT & ZCFNQWMXPTVUY \\
51 & 47 & ZGRVKMJWOXYUT & ZCJQWVPLUOSYX \\
52 & 47 & ZDTLNJRXWSPVY & ZCGNPWKXTRVUY \\
\bottomrule
\end{tabular*}}\hfill
{\fontsize{8.8}{10.9}\selectfont\ttfamily
\begin{tabular*}{.477\linewidth}[t]{@{\extracolsep{\fill}}rrll@{}}
\toprule
$k$ & $w$ & $P_0$ & $P_1$\\
\midrule
53 & 47 & ZEQWLPJNVUYSX & ZCFISXYRUPVTW \\
54 & 47 & ZEGRMWOSUTPVY & ZCFNQWMXPTVUY \\
55 & 47 & ZFRTJYNWMUPXV & ZCJQWVPLUOSYX \\
56 & 47 & ZGRTQYLKSNWVX & ZCGNPWKXTRVUY \\
57 & 47 & ZGNUIYRPSXOTW & ZCFISXYRUPVTW \\
58 & 47 & ZGNMHLSRYVQXW & ZCFNQWMXPTVUY \\
59 & 47 & ZDFSRPMOTVUWY & ZCJQWVPLUOSYX \\
60 & 47 & ZFKNGYPVWSTRX & ZCGNPWKXTRVUY \\
61 & 47 & ZIQTYXKWOUNRV & ZCFISXYRUPVTW \\
62 & 47 & ZEVYJOQSWRXPU & ZCFNQWMXPTVUY \\
63 & 47 & ZEIMNWOYPXUSV & ZCJQWVPLUOSYX \\
64 & 47 & ZDRVTQMPNLWYX & ZCGNPWKXTRVUY \\
65 & 47 & ZCGVYTXOSRWPU & ZCFISXYRUPVTW \\
66 & 47 & ZGEPWNSRLXVTY & XPSEJZYTMRUWV \\
67 & 47 & ZEOYLKRTSUPXW & JWZLPIKTSUYRX \\
68 & 47 & ZGQWFYXNSVPUT & RNUXPMWLZKQVY \\
69 & 47 & ZCSOXJTNQPVYW & JWZLPIKTSUYRX \\
70 & 47 & ZCWSHXOYPVURT & ZCGNPWKXTRVUY \\
71 & 47 & ZHDSJXPVNUYTW & CNKZIYSOUWVRX \\
72 & 47 & ZCFOUKXRSQWVY & RJSGXUTZOQNVY \\
73 & 47 & ZCGWUQMXRVPTY & ZCFISXYRUPVTW \\
74 & 47 & ZFJISRPQMWYVX & MRTHPKZOLUYVX \\
75 & 47 & ZHYKSWQLUROXV & RYISXPLTKQVZW \\
76 & 47 & ZCHVXQLYWTSUR & RJSGXUTZOQNVY \\
77 & 47 & ZCFLWPTXQVSRY & JWZLPIKTSUYRX \\
78 & 47 & ZCFSNLOYUVXTW & ICGLWXUQYPTVZ \\
79 & 47 & ZCFNUWMTROVYX & ZCFISXYRUPVTW \\
80 & 47 & ZCFMLYUTVQSWX & RYDMQUXZLPTVW \\
81 & 47 & ZCGVNXUYOQSWT & RYDMQUXZLPTVW \\
82 & 47 & ZCGVNWSPMXTUY & GMZTWIJYUSPXV \\
83 & 47 & ZCFNYXWUROSTV & CNKZIYSOUWVRX \\
84 & 47 & ZCFMKNTVUYSXW & MRTHPKZOLUYVX \\
85 & 47 & ZCHLVRWSPOTYX & DFWLHTXURVQYZ \\
86 & 47 & ZCGVQXORYNTUW & CNKZIYSOUWVRX \\
87 & 47 & ZCLTOKMSXURWY & ICGLWXUQYPTVZ \\
88 & 47 & ZCGTNXPSWROVY & RYDMQUXZLPTVW \\
89 & 47 & ZDLTJQIWPVUYX & RYDMQUXZLPTVW \\
90 & 47 & ZCLQMVNYOTRWX & CUJTRWYNOMXZV \\
91 & 47 & ZHKGXUMVQWYRT & RYISXPLTKQVZW \\
92 & 47 & ZGRWMOLSPYQUX & ZCGNPWKXTRVUY \\
93 & 47 & ZHTSXPLUNMRYW & CNKZIYSOUWVRX \\
94 & 47 & ZFUWYSKRTNXPV & MRTHPKZOLUYVX \\
95 & 47 & ZLNMXIYTOQRWV & YRXSWMULJTQZV \\
96 & 47 & ZUISNGXVMOTYW & CNKZIYSOUWVRX \\
97 & 47 & ZSERYJNQUPXTW & FNZVKXRMUSPTY \\
98 & 47 & ZCWKXLQTVPRYU & HMLTZRKQOPYXW \\
99 & 47 & ZUINSOKWRQPVY & ILEOTXMPRQZYW \\
100 & 47 & ZLUSXJPMWQOTY & DIWNTLRUSQPXZ \\
101 & 52 & ZRLXJIHWUYVTS & HYDZWQUPSNXTV \\
102 & 6 & ZJXOQGNMRVYUW & QMJPYXHNTOVZW \\
103 & 47 & ZXSJQNIKWRVYU & FTEWPNLXVQYSZ \\
104 & 47 & ZDTFUXOMSQYWV & HPNTMLKROSZYX \\
\bottomrule
\end{tabular*}}\par
\endgroup
\clearpage
\section{Representatives with \texorpdfstring{$2p$}{2p} incompatible pairs}\label{app:reps}
The following tables give one representative of each class in
Theorem~\ref{census}. For each $p$ we number the rows by $i$.
The number $r$ counts the repeated lengths in $P$, and $t$ is
the unique failed shift in $\{1,\ldots,p-1\}$. The incompatible
pairs are $\{A_j,A_{j+t}\}$ for $j\in\Z_{2p}$.

Decode the words $P,Q$ as in Appendix~\ref{app:spectrum}. In the
order in which the edges are read, their layer differences are
the bits of $u,v$, respectively, starting with the least significant
bit. Thus the $j$th edge of $P$ has bit
$\lfloor u/2^{j-1}\rfloor\bmod 2$, and similarly for $Q$ and $v$.
This includes the two edges at $\Star$. Use these data directly
in Proposition~\ref{balanced}. The relative multiplier has already
been applied to $Q$.

The lists certify the lower bounds on the numbers of classes.
The upper bounds use the exhaustive enumeration in
Section~\ref{spectra}.
\begingroup
\setlength{\tabcolsep}{1.05pt}
\par\medskip\noindent
\begin{minipage}[t]{.485\linewidth}
{\fontsize{8.65}{12.2}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=5$\qquad $K_{22}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
1 & 0 & 4 & JEGFI & 10 & BEHIJ & 21 \\
2 & 0 & 4 & JEGFI & 10 & BJHGI & 7 \\
3 & 0 & 4 & JEGFI & 10 & JDFIH & 25 \\
4 & 0 & 4 & JEGFI & 30 & JFEGI & 1 \\
5 & 1 & 1 & BIGHJ & 8 & EDFJI & 29 \\
6 & 1 & 1 & DEGJI & 1 & BJGIH & 15 \\
7 & 1 & 1 & DEGJI & 22 & JDFIH & 5 \\
8 & 1 & 1 & DEIJH & 2 & DFEJI & 27 \\
9 & 1 & 3 & CHGIJ & 8 & ECGHJ & 29 \\
10 & 1 & 3 & CHGIJ & 13 & EDFHJ & 17 \\
11 & 1 & 3 & GIEHJ & 14 & DFEJI & 10 \\
12 & 1 & 4 & CHEJI & 22 & BEHIJ & 18 \\
13 & 1 & 4 & IEDJH & 4 & GIJEH & 30 \\
14 & 1 & 4 & IEDJH & 7 & EDFJI & 24 \\
15 & 1 & 4 & IEDJH & 16 & CEHGJ & 27 \\
\bottomrule
\end{tabular*}}
\par\medskip\noindent
{\fontsize{8.65}{12.2}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=7$\qquad $K_{30}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
1 & 0 & 5 & EGFJNKM & 111 & FEMJINL & 32 \\
2 & 2 & 1 & MGKLIJN & 43 & JNDMHKL & 42 \\
3 & 2 & 4 & DCGJNKM & 15 & MJDINLK & 21 \\
\bottomrule
\end{tabular*}}
\par\medskip\noindent
{\fontsize{8.65}{12.2}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=11$\qquad $K_{46}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
1 & 0 & 1 & PDHRJQONVUT & 1066 & CQPMSLKONVU & 1002 \\
2 & 0 & 1 & QTENSOIMRVU & 1375 & ULFVRMOQNPT & 140 \\
3 & 0 & 2 & NSUTMIQJRVP & 1146 & KJIHGVUTSRQ & 248 \\
4 & 0 & 2 & PCRUOJTKVQS & 1278 & GEMUHRQSVOT & 1344 \\
5 & 0 & 2 & UHMKSIPNVTR & 48 & UKGRJPVOSNT & 1015 \\
6 & 0 & 3 & DRPSKNTJVOU & 1590 & CRQTKHSNOUV & 1888 \\
7 & 0 & 3 & NFEJOKSVTUR & 525 & IFPSJQVLOTU & 1259 \\
\bottomrule
\end{tabular*}}
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}
{\fontsize{8.65}{12.2}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=11$\qquad $K_{46}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
8 & 0 & 5 & BGFKRPSVUQT & 1851 & SEMKNTVJQUR & 1120 \\
9 & 0 & 5 & TJOKRGNMVUS & 1791 & HSPNGTOVLQU & 128 \\
10 & 0 & 6 & FQGMHUPSVOT & 1647 & DTSQUOVRLPN & 97 \\
11 & 0 & 6 & FQKNITJVSPU & 1548 & HTOIGLSNUQV & 1147 \\
12 & 0 & 6 & SDRQOUIMPVT & 1357 & JIHNMLKRQUV & 1681 \\
13 & 0 & 7 & BIHONTMRVUS & 221 & UEDPONMSRQV & 1697 \\
14 & 0 & 7 & BIMGNTORVSU & 1251 & UIGJONVTQPS & 737 \\
15 & 0 & 7 & GIFRQJTVNSU & 108 & OQPFKJMUVRT & 2002 \\
16 & 0 & 7 & RNPSKJUIVOT & 573 & QELVRIOKUST & 410 \\
17 & 0 & 8 & RTPNHMOJQVU & 1062 & MSPHKGLRUQV & 1267 \\
18 & 0 & 9 & GTQMFRPONVU & 1275 & JPFSGTNLQUV & 1030 \\
19 & 0 & 9 & MGIRHJTVUPS & 1376 & RFKMLHSVPUT & 1765 \\
20 & 0 & 10 & EJDKQORVPTU & 811 & OVUJNMLKSQT & 1810 \\
21 & 1 & 1 & VNQHIKPLSRU & 1846 & TVEQLOMPNUS & 270 \\
22 & 1 & 2 & VIORGTLSQNU & 1948 & JCVGUTQPOSR & 1108 \\
23 & 1 & 2 & VJGNLKMRQSU & 1500 & JIUTFQPMVSR & 1856 \\
24 & 1 & 3 & VPOTSUKJRQN & 16 & QVDLTPJMUSR & 1023 \\
25 & 1 & 5 & VJLIHRTOSUQ & 704 & DOSTJLPUMVR & 1767 \\
26 & 1 & 5 & VJTMOLKUPQS & 642 & MVSGJTUPONR & 1495 \\
27 & 1 & 6 & VCMTKJLQPUS & 1096 & MSJFIPKTVUR & 2026 \\
28 & 1 & 6 & VNJLUTPMKSR & 988 & GVQHNRPMLTU & 294 \\
29 & 1 & 7 & VDQIRPNMUST & 50 & JHTFSNMUOVR & 1014 \\
30 & 1 & 7 & VSUGQJNRMTP & 1428 & MCFJTKQSRUV & 1896 \\
31 & 1 & 9 & VIHPRTMLSOU & 400 & RIKFQHMUTSV & 1847 \\
32 & 1 & 9 & VOJIKGRSUPT & 1528 & EITMNQJLUSV & 1098 \\
33 & 1 & 10 & VFLKHSJRPUT & 1034 & MVQSRKJLOPU & 1907 \\
34 & 1 & 10 & VUHNRGLPOTS & 872 & BELSNTMVQRU & 1930 \\
35 & 2 & 8 & JDUFKPOVRQT & 27 & RFKMLHSVPUT & 1703 \\
36 & 2 & 8 & ORUJQHNSTVP & 1449 & ISFPTHVQUOR & 1240 \\
37 & 2 & 10 & SKHRGNMTVUQ & 1701 & QEHRSNMLUPV & 1240 \\
\bottomrule
\end{tabular*}}
\end{minipage}\par
\endgroup
\clearpage
\subsection*{The 69 classes at order 54}
For odd $t$ the nonisolated part of the graph of incompatible
pairs is a single $26$-cycle. For even $t$ it consists of two
$13$-cycles. In row 69, $r=4$ and $t=1$. This is the example
written out at the end of Section~\ref{spectra}.
\begingroup
\setlength{\tabcolsep}{1pt}
\par\medskip\noindent
\begin{minipage}[t]{.485\linewidth}
{\fontsize{8.5}{13.5}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=13$\qquad $K_{54}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
1 & 0 & 1 & ZIYFPWMSQXVRU & 3558 & DXJKTVYQNWZUS & 5424 \\
2 & 0 & 2 & ZSMHWGPUYQTRX & 6276 & OFHGVZTSRXUQY & 3511 \\
3 & 0 & 2 & ZYIMUGSQPXRWV & 7026 & CNKZIYSOUWVRX & 5388 \\
4 & 0 & 3 & ZRVSWTLYKPQOX & 7330 & OEWNYVPJZURSX & 3444 \\
5 & 0 & 4 & ZNEXMRPYSOQWV & 8130 & ZIMONTLKPYVUX & 2315 \\
6 & 0 & 4 & ZNWLJMRIUQYVX & 636 & JYUWQPHMVNTXZ & 4339 \\
7 & 0 & 4 & ZPNIFYLSQWVTX & 58 & ZRDXIUWSQPOVY & 2011 \\
8 & 0 & 5 & ZQXKNIOTLWVSY & 2244 & FLGMHXVZTWQYU & 6590 \\
9 & 0 & 5 & ZUOGNLWSRPQVY & 5908 & DFNWXRKPSYTZV & 2533 \\
10 & 0 & 5 & ZWYXLPUQTRMOV & 514 & VIUGKPTLXWSRZ & 8186 \\
11 & 0 & 6 & ZHNLSOIKWTVYX & 5928 & OJFWPQYNMRZXV & 5913 \\
12 & 0 & 6 & ZSXEMVTORUPQY & 5298 & KJVHNLSTPQWZY & 7491 \\
13 & 0 & 7 & ZFEJRYUPTWOXV & 4608 & KPYGVHNQTXUSZ & 8182 \\
14 & 0 & 8 & ZDTFUXOMSQYWV & 7422 & HPNTMLKROSZYX & 1296 \\
15 & 0 & 8 & ZGYRUXNTKOVWS & 1590 & ZFWUHRPTLYVQX & 2917 \\
16 & 0 & 8 & ZHYGVQWKSUXTR & 4578 & EMQINPOTLXVWZ & 5305 \\
17 & 0 & 8 & ZKRFYLVPTUQSX & 6140 & GNMIXOJZWSYVU & 2208 \\
18 & 0 & 9 & ZRTHFVKXQPUWY & 7580 & MVGIWURLTOSXZ & 5344 \\
19 & 0 & 9 & ZVGOSIQRLTXUY & 4172 & QPHMTLJKVSYZX & 7527 \\
20 & 0 & 10 & ZCSVIOTQPNWXY & 3570 & MWZSXJIPTRQYV & 364 \\
21 & 0 & 10 & ZJEUIWVQSRYPX & 6078 & HDKUQZROPYTVX & 4640 \\
22 & 0 & 10 & ZXDWIMQVUSYTR & 470 & OFZILVJSWTYRX & 764 \\
23 & 0 & 11 & ZFUIPHSWRTQYX & 7356 & LKHFXSOTPVRYZ & 6226 \\
24 & 0 & 11 & ZIYSNTWPKROVX & 1340 & RXMSJTHQZNUWY & 7572 \\
25 & 0 & 11 & ZPDXWOLSYMTVU & 5262 & RHNIZGLUYVXTW & 5213 \\
26 & 0 & 11 & ZUQIHLPTOXVSY & 5106 & CPVNKQOMURZWY & 5142 \\
27 & 0 & 12 & ZKFLJVTSQUPXY & 4152 & CWJTRXPYNMVUZ & 8116 \\
28 & 0 & 12 & ZKRTJXSIPOUWY & 7692 & LYENRXIQZUTVW & 6000 \\
29 & 1 & 1 & XFUMTWOPLYZVS & 2431 & BXFWVTRMQPUYZ & 5153 \\
30 & 1 & 1 & XGSFTVJOPUZWY & 6373 & FTEWPNLXVQYSZ & 4871 \\
31 & 1 & 1 & YROSJIMPTUZXW & 443 & ZERJTWYNOSUQX & 2649 \\
32 & 1 & 2 & OVUSXGKRMQZTY & 97 & BKNHOVMXSRWYZ & 8058 \\
33 & 1 & 2 & PVGLXORUMWZSY & 7003 & HPIEVJZQUYXTW & 5186 \\
34 & 1 & 3 & BOTIUXMQPRZVY & 936 & ILXWZOMTYNQVU & 6038 \\
35 & 1 & 3 & CMIUWLTPOZXSY & 3568 & JEZWTRPOMVSUY & 1830 \\
\bottomrule
\end{tabular*}}
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}
{\fontsize{8.5}{13.5}\selectfont\ttfamily
\begin{tabular*}{\linewidth}[t]{@{\extracolsep{\fill}}rrrlrlr@{}}
\toprule
\multicolumn{7}{@{}l}{\normalfont\small $p=13$\qquad $K_{54}$}\\[1.5pt]
$i$ & $r$ & $t$ & $P$ & $u$ & $Q$ & $v$\\
\midrule
36 & 1 & 3 & ODIGMRSPTZUYX & 6589 & BFYSNXKRWVUTZ & 6720 \\
37 & 1 & 3 & OQUEXKRLSTZVY & 4102 & WHLGUTPRVNQXZ & 4863 \\
38 & 1 & 4 & YLOKMGWQSZVUX & 4404 & GTYMQVOZKWPUX & 3811 \\
39 & 1 & 5 & IMGEOVLRZSWYX & 1704 & UTOIHWKYVNRXZ & 5370 \\
40 & 1 & 5 & SPTGUYJOWQXZV & 5703 & ZERJONXUPMYWV & 235 \\
41 & 1 & 5 & SRYXJQPOUVMZW & 648 & LJVEHMRWXSUTZ & 8139 \\
42 & 1 & 5 & WPEMVOJLQZYXU & 3424 & BKGLVSNPYXUTZ & 7957 \\
43 & 1 & 6 & QDKXTJIWVZSUY & 1288 & FJNMQILUZWXTY & 7095 \\
44 & 1 & 6 & VCHXPOTMWUZSY & 6241 & SHLNZRVJOPXYW & 1980 \\
45 & 1 & 7 & BYJHKUSWTZQXV & 2398 & QCXVYRKWNTOUZ & 5538 \\
46 & 1 & 7 & UKQIWMHYOZRVX & 2173 & UMSVZYILXTQPW & 1746 \\
47 & 1 & 8 & CSETMLKRZYWVX & 7922 & OCTXUPNMLZYWV & 771 \\
48 & 1 & 8 & IDGTRXKOSZWVY & 5626 & YUFIQZNTOWVXS & 2344 \\
49 & 1 & 9 & BXLTWIRKPZVUY & 5447 & TEQFWSNKRVZXY & 5800 \\
50 & 1 & 10 & BQKVXIPTWSZRY & 3047 & OJFWPQYNMRZXV & 3138 \\
51 & 1 & 11 & FYQSLXRJOUZWV & 370 & TNXLYPVQMKRUZ & 6735 \\
52 & 1 & 11 & PIUXSWJLMZTRY & 4096 & SIRPUHZOQMWXY & 8175 \\
53 & 1 & 11 & THQUWOJYVMZRX & 203 & ZEYSNLVJUTXRW & 3321 \\
54 & 1 & 12 & BLRTVYJOSQZWX & 4887 & VHQTNMOZYLRWX & 1506 \\
55 & 1 & 12 & DHLFYTOWPZXVU & 1362 & UCTSHYXORPVQZ & 7770 \\
56 & 1 & 12 & LGKRVIJSZPXWY & 7832 & TKHXSQWJOUPVZ & 5924 \\
57 & 1 & 12 & WCJOKXSLUZQYV & 5592 & FTEWPNLXVQYSZ & 6712 \\
58 & 2 & 1 & ZIKLVWMSXQYRU & 3736 & LHZTIGQWUSXRY & 1510 \\
59 & 2 & 3 & ZSKJVUMRNXPTY & 2516 & SEVTKPWUNROZY & 7904 \\
60 & 2 & 4 & ZCMHGLUQSWTYX & 2954 & RDYQLOMXTNWZV & 6791 \\
61 & 2 & 5 & ZDJNXKRLSTQVY & 3070 & RJOGLPNMVZXUY & 6656 \\
62 & 2 & 6 & ZIQUGNOKWRSXY & 6216 & ISXTLHRNYPZWV & 6005 \\
63 & 2 & 8 & ZDXNJURPSOYWV & 4988 & ZEYSNLVJUTXRW & 6721 \\
64 & 2 & 10 & ZTELJQNRWPVUY & 7490 & PLZWJXIVTQOUY & 2918 \\
65 & 2 & 11 & ZHYKGOSRMQUVX & 1424 & IPYTVHROQSNXZ & 7996 \\
66 & 2 & 12 & ZIRUWQPMXLTYV & 96 & OCVUIKMSWTRXZ & 7135 \\
67 & 3 & 6 & KMLIYRQSOZWXV & 7420 & PITNYXZJWMSVU & 2121 \\
68 & 3 & 7 & PCTJIXWOQSZYV & 2731 & BQWMIVXSORPYZ & 6257 \\
69 & 4 & 1 & ZJKPQHISTWYVX & 5458 & PRELMZYNXQSWV & 1404 \\
\bottomrule
\end{tabular*}}
\end{minipage}\par
\endgroup
\medskip
For a direct check of distinctness, compute $h(F,J)$ as in
Section~\ref{cert} for each compatible pair. The resulting
multisets distinguish all $69$ rows. This test needs no choice
of a distinguished vertex or of an ordering of the factors.

\end{document}